\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,enumitem,fancyhdr}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{19,63,87}
\definecolor{accent}{RGB}{0,109,107}
\definecolor{clay}{RGB}{147,64,31}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Combinatorial criteria and structural properties of positive partitions in Weyl groups},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\setlist{itemsep=2pt,topsep=5pt}
\newcommand{\keepblock}[1]{%
  \par\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax
    \newpage
  \fi}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\RR}{\mathbb R}
\DeclareMathOperator{\lcm}{lcm}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\vac}{\lvert\varnothing\rangle}
\newcommand{\av}[1]{\langle #1\rangle}
\numberwithin{equation}{section}
\title{\bfseries Combinatorial criteria and structural properties\\of positive partitions in Weyl groups}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}

\begin{abstract}
Lusztig calls a nonidentity conjugacy class of a Weyl group positive
if its Hecke trace polynomial has nonnegative coefficients.
The elliptic classes in types \(B,C,D\) are indexed by partitions
of the rank, with an even number of parts in type \(D\).
We give an exact criterion for three parts and prove that distinct
submultiset sums imply positivity under all sufficiently large even
dilations, with a uniform bound for each number of parts.
For a fixed tail and a fixed multiplicity of the largest part, we
prove that positivity is eventually periodic in that part and
describe the positive lengths by families of arithmetic progressions.
\end{abstract}

\section{Introduction}\label{intro}

For an element \(w\) of a finite Weyl group \(W\), conjugation
by \(w\) permutes the natural basis of the group algebra. Its
trace is the order of the centralizer, the subgroup of elements
commuting with \(w\).
Lusztig \cite[\S1]{positive} studies a polynomial refinement of
this count. Let \(q\) be an indeterminate and let \(\HH(W)\) be
the Iwahori--Hecke algebra with standard basis \((T_x)_{x\in W}\)
and relation \((T_s-q)(T_s+1)=0\) for each simple reflection \(s\).
The length of an element is the least number of simple reflections
in a word for it. For \(w\) of minimum length in its conjugacy class,
put
\[
    N_w(q)=\Tr_{\HH(W)}\bigl(h\longmapsto T_w h T_{w^{-1}}\bigr).
\]
The polynomial is independent of the minimum-length representative
and specializes at \(q=1\) to the centralizer order
\cite[\S1(a)]{positive}, \cite[Theorem~3.1(2)]{HN}. Following
\cite[\S1]{positive}, we call a nonidentity class \emph{positive} if
\(N_w(q)\in\NN[q]\), where \(\NN=\{0,1,\ldots\}\).

An element is \emph{elliptic} if it fixes no nonzero vector in the
reflection representation. It is \emph{regular} in Springer's sense
\cite{Springer} if it has a complex eigenvector outside all reflecting
hyperplanes. Lusztig proved positivity for regular elliptic classes
and exhibited further positive classes, including examples in
\(B_5\) and \(B_6\) \cite[\S\S3--4]{positive}. He asked for a
description of the positive classes in \(B_n\) and \(D_n\)
\cite[Problem~\(236^*\), part~(d) of the preprint]{problems}.
The convention in \cite[\S3]{problems} includes the identity
class, as does \cite{Z1}. The two conventions agree for the
elliptic classes considered here.

In types \(B_n,C_n,D_n\) we use signed permutations of
\(1,\ldots,n\). Each arrow of an ordinary permutation carries a sign.
Type \(D_n\) is the subgroup of elements with an even number
of minus signs. A cycle is \emph{negative} if the product of its signs is
\(-1\). Ellipticity means that all cycles are negative. Their lengths
form a nonempty partition \(\lambda=(\lambda_1\ge\cdots\ge\lambda_r>0)\)
of \(n=\sum_i\lambda_i\), which determines the class
\cite[Propositions~24--25]{Carter}, \cite[\S3.4]{GP}. Types \(B_n\) and \(C_n\) have the same Coxeter
system. We use \(\delta=1\) for both and \(\delta=0\) for \(D_n\),
where \(n\ge4\) and \(r\) must be even. Write \(N^\delta_\lambda\)
for the corresponding polynomial, and call \(\lambda\) positive in
the indicated type when its class is positive. For instance,
the trace for \((2,1,1)\) in \(B_4\)
takes the value \(32\) at \(q=1\) and has coefficient \(-4\)
at \(q^7\) (Example~\ref{matchnegative}).

The choice of representative links this question to the
character theory of Hecke algebras.
Geck and Pfeiffer \cite{GPpaper,GP} established the conjugacy
properties needed to evaluate Hecke characters on such elements.
He and Nie \cite{HN} gave a geometric proof for finite Coxeter
groups. Special choices of representatives also enter the study
of powers of braid lifts by Geck and Michel \cite{GM} and
Lusztig's map from Weyl group classes to unipotent classes
\cite{LusUnip}. Here a representative built one negative cycle at
a time allows us to evaluate the trace by adding one strip of boxes
at a time. The representations of Ariki and Koike \cite{AK} and
the character rules of Halverson and Ram \cite{HRclassical,HR}
supply the weights. Related character formulas in terms of symmetric
functions are due to Ram \cite{Ram} and Shoji \cite{Shoji}.
The weights have signs, so even a sum of character squares can have
negative coefficients.

The partition abacus \cite[\S2.7]{JK} records a strip addition by
the move of a single particle. For the relation between strips and
operators on partitions see also Lam \cite{Lam}. With a separate
abacus for each diagram, the sum of squares is a matrix entry to
which Wick's pairing identity \cite{Ok,Wick} applies. This leads to
our first criterion. Cauchy's determinant identity \cite{Kratt}
turns the same pairings into weighted integral flows on an ordered
graph. The underlying flows occur in the theory of flow polytopes
\cite{MM}. In our expansion each connected component has its own
weight, and the coefficients can be recovered from matchings on
even polygons, a special case of the monomer--dimer model
\cite{HL}.

In double Hurwitz theory the two prescribed ramification profiles
of a branched cover yield walls where subsums agree
\cite{GJV,SSV,CJM}. Such equalities appear in particle operators
\cite{OP,Johnson}. Here the profiles are two copies of the same
partition. A submultiset specifies how many copies of each part
value are taken. Equality of sums for two distinct submultisets
persists under dilation. For distinct parts, excluding such
equalities recovers the distinct subset sums condition
\cite{Bohman,DFX}.

Olsson's strong decrease condition for sign classes in symmetric
groups \cite[Proposition~3]{Olsson} compares each part with the
sum of its successors. We allow repeated lengths by tracking beads
and ribbon signs \cite{Fayers,Wildon}. Varying the largest part
then leads to vector partition functions \cite{Sturmfels}.
To describe sets of positive lengths we combine polynomial sign
conditions \cite{BPR}, a lattice polygon estimate in the spirit
of Jarn\'ik \cite{Jarnik}, and the covering argument of
Goemans and Rothvoss \cite{GR}.

The companion papers \cite{Z1,Z3} study classification and geometry.
The interval polynomials of \cite{Z1} concern a fixed partition.
Here we derive their dependence on a parameter directly from
cycles, independently of either paper.

For a positive integer \(t\), the \emph{dilation} \(t\lambda\)
multiplies each part by \(t\). Inside a partition, \(t^k\) means
\(k\) copies of \(t\). Write \(g(\lambda)\)
for the least absolute difference of the sums of two distinct
submultisets, allowing the empty one. For example,
\((5,2,2)\) has sums \(0,2,4,5,7,9\), so \(g=1\), whereas
\((2,1,1)\) has \(g=0\) since \(2=1+1\).
Write \(\ell(\mu)\) for the number of parts of \(\mu\), and
\((d^k,\mu)\) for \(k\) copies of \(d\) followed by \(\mu\).
Write \([q^j]F\) for the coefficient of \(q^j\) in \(F\).

\keepblock{12\baselineskip}
\begin{theorem}\label{main}
With the above rank and parity conventions, we have the following.
\begin{enumerate}[leftmargin=2.6em]
\item[\textup{(A)}] In types \(B,C\), a partition
\((a,b,c)\), \(a\ge b\ge c>0\), is positive if and only if
\(a-b\) is even or \(a>b+c\).
\item[\textup{(B)}] For each \(r\ge1\) there is a bound \(T_r\)
such that if \(\lambda\) has \(r\) parts and \(g(\lambda)>0\), then
\(t\lambda\) is positive for every even \(t\ge T_r\).
For each odd \(k\ge13\), the trace polynomials of \((kt,t^k)\)
have a negative coefficient for all sufficiently large integers \(t\).
\item[\textup{(C)}] Fix a nonempty tail \(\mu\) of size \(m\)
and a positive integer \(k\), with \(k+\ell(\mu)\) even in
type \(D\). For all sufficiently large \(d\), positivity of
\((d^k,\mu)\) depends only on \(d\bmod k\). The threshold is
at most a constant depending only on \(k+\ell(\mu)\) times \(m+1\).
\end{enumerate}
\end{theorem}

Section~\ref{prelim} gives the character and operator identities
and the background on lattice points. Section~\ref{partstests}
derives two equivalent criteria, by matching cycles and by counting
domino placements. Section~\ref{three} proves \textup{(A)} and
treats strong decrease. Sections~\ref{sumgap} and~\ref{equal}
prove the two assertions of \textup{(B)}.
Section~\ref{blocksection} proves \textup{(C)}, describes the
additive structure for \(k=1\), and also considers varying \(k\).
Section~\ref{families} describes sets of positive partitions on
affine lines and at fixed rank.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\textbf{AI disclosure.}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\end{minipage}
\par

\section{Preliminary}\label{prelim}
\subsection{The representative and its length}

We use the usual signed permutation realization \cite[Ch.~3]{GP}.
Write \(\tau\) for the sign change of coordinate \(1\) and \(s_i\)
for the interchange of coordinates \(i,i+1\). The generators in
type \(B_n\) are \(\tau,s_1,\ldots,s_{n-1}\). Type \(D_n\) consists
of the signed permutations with an even number of sign changes,
with simple generators \(\tau s_1\tau,s_1,\ldots,s_{n-1}\).
Call \(s_1\) and \(\tau s_1\tau\) the two fork generators in
type \(D\). A signed permutation acts on the indices
\(\{\pm1,\ldots,\pm n\}\) by the convention \(w(-i)=-w(i)\).
We allow the signed permutation group on one letter in type \(B\).
By the classification of elliptic classes
\cite[\S3.4]{GP}, \cite[\S1.6]{LusUnip}, these classes are
parametrized by the lengths of their negative cycles, with no
splitting in type \(D\).

Write \(\ell(w)\) for Coxeter length. A word of length \(\ell(w)\)
representing \(w\) is reduced. For the class of \(\lambda\) the
minimum length is \(L_\delta\), where
\begin{equation}\label{parameters}
 L_B=n+2\sum_{i=1}^r(i-1)\lambda_i
     =n+2\sum_{i<j}\min(\lambda_i,\lambda_j),
 \qquad L_\delta=L_B-(1-\delta)r .
\end{equation}
This is the length formula of \cite[\S3.4]{GP}, in the form
given in \cite[\S\S2.2--2.3]{LusUnip}. We number the simple
reflections starting at the sign change, reversing the convention
in \cite{LusUnip}.

Process \(d=\lambda_r,\ldots,\lambda_1\) in that order. If \(m\)
coordinates have already been used, take the block
\[
        s_m\cdots s_1\,\tau\,s_1\cdots s_{m+d-1},
\]
with empty strings omitted. This is the product of the sign change
at \(m+1\) and the cycle \((m+1,\ldots,m+d)\), in that order.
Write \(w\) for the ordered product of the blocks. Each block
uses \(2m+d\) letters, one of them \(\tau\).
This gives \(L_B\) letters in total. In type \(D\), push the
\(\tau\)'s to the right, replacing \(s_1\) by \(\tau s_1\tau\)
when conjugated and canceling the final pairs of \(\tau\)'s.
The resulting word uses \(L_B-r\) simple generators of type \(D\).
Thus both words are reduced by \eqref{parameters}.

We use the standard basis and length-additive multiplication
\(T_uT_v=T_{uv}\) for \(\ell(uv)=\ell(u)+\ell(v)\)
\cite[Ch.~8]{GP}. In particular \(T_w\) is the product along
a reduced word. A character \(\chi\) is the trace in a
representation. Any two elements of minimum length in the same
conjugacy class are strongly conjugate \cite[Theorem~3.1]{HN}.
Their basis elements are therefore conjugate by units over the
parameter field \cite[8.2.6(b)]{GP} and have the same character
values. For the equal-parameter algebra, Lusztig's trace identity
\cite[\S1(a)]{positive} gives
\[
             N_w(q)=\sum_\chi\chi(T_w)^2 ,
\]
where \(\chi\) runs over the irreducible characters of the
split algebra over \(\mathbb Q(\nu)\), \(q=\nu^2\).
In particular this trace is independent of the minimum-length
representative.

We recall the degree and symmetry formulas
\cite[\S2(d)--(f)]{positive}. For our elliptic representatives
\(N^\delta_\lambda\) is monic of degree \(2L_\delta\) and
\(N^\delta_\lambda(q)=q^{2L_\delta}N^\delta_\lambda(q^{-1})\).
Indeed the representative has full support, meaning that every
simple reflection occurs in a reduced expression. Otherwise it
would fix a nonzero vector orthogonal to all the simple roots used.

\subsection{From the ribbon character rule to the trace}

Take the type \(B\) algebra with
\((T_\tau-u_X)(T_\tau-u_Y)=0\), initially for independent parameters.
Rescaling \(T_\tau\) to \(S=-T_\tau/u_Y\) preserves the braid
relations and gives \((S+u_X/u_Y)(S+1)=0\), the usual
two-parameter presentation. In particular, the preceding
conjugacy argument applies. In rank one the negative cycle
is \(\tau\) of length one and the two one-dimensional characters
take values \(u_X,u_Y\), so the two-sided trace is \(u_X^2+u_Y^2\).
The two specializations we need are
\[
 u_X=q^\delta,\quad u_Y=-1,\qquad
 \epsilon_X=\delta,\quad\epsilon_Y=0,\qquad
 \sigma_X=1,\quad\sigma_Y=-1.
\]
Thus \(u_Z=\sigma_Z q^{\epsilon_Z}\) for \(Z=X,Y\). A partition \(\rho\) has diagram
\(\{(i,j):1\le j\le \rho_i\}\), and the content of a box is \(j-i\).
A bipartition is an ordered pair of partitions. We call the
positions of its two diagrams the colors \(X,Y\), with bits
\(1,0\), respectively. A skew diagram is the difference of a
diagram and a subdiagram.
A ribbon is a nonempty connected skew diagram without a \(2\)-by-\(2\)
square, with adjacency along edges. Its height is the number of its occupied
rows minus one. Write \(y\) for the content of its northeast end, the last
box of its top row. This is its maximum content.

Write \(\rho'\) for the transpose of \(\rho\), with
\(\rho'_j=\#\{i:\rho_i\ge j\}\).
For \(i\ge1\) write
\[
        \mathcal J_i=T_{s_{i-1}}\cdots T_{s_1}T_\tau T_{s_1}\cdots T_{s_{i-1}},
 \qquad B_{m,d}=\mathcal J_{m+1}T_{s_{m+1}}\cdots T_{s_{m+d-1}} .
\]
The product of the \(B_{m,d}\) in the order above is \(T_w\).
By Ariki and Koike \cite{AK} and the Murnaghan--Nakayama rule of
Halverson and Ram \cite[Theorems~2.4, 2.15 and 2.17]{HR}, the
irreducible characters of the generic algebra are indexed by the
bipartitions \(C\) of total size \(n\). The value at \(T_w\)
is the sum of the weights of chains from the empty pair to \(C\),
multiplying the step weights along each chain. The step for
\(B_{m,d}\) adds a ribbon of size \(d\) in color \(Z\) with weight
\begin{equation}\label{ribbonweight}
                         q^m(-1)^{\mathrm{height}}u_Z q^y .
\end{equation}

For clarity, we translate the conventions of \cite{HR}, using
the numbering in its preprint, especially (2.5) and (2.9)--(2.11).
Their generators are \(T_\tau\)
and \(\nu^{-1}T_{s_i}\), so \(B_{m,d}\) is
\(\nu^{2m+d-1}R^{(1)}_{m+1,m+d}\) in their notation.
For exponent one, Theorem~2.17 of \cite{HR} gives zero unless
the added shape is a single ribbon. For a ribbon of \(a\) rows
and \(b\) columns the factor in their normalization is
\(\nu^{b-1}(-\nu^{-1})^{a-1}\) times a corner quotient.
Writing the residue of box \((i,j)\) as \(u_Zq^{j-i}\), this
quotient multiplies the residues at boxes with neither an upper
nor a left neighbor and divides by those at boxes with both.
Equivalently, use the first box of every row in the numerator
and the last box of every row except the top one in the
denominator, canceling common boxes. Consecutive rows overlap
in a single column, so each upper row's first box and the next row's last box
contribute a ratio \(q\).
The bottom left box has content \(y-d+1\). The quotient is
therefore \(u_Zq^{y-d+1+a-1}=u_Zq^{y-b+1}\), giving
\eqref{ribbonweight} since \(a+b=d+1\).

Write \(f_C(q)\) for this character sum after specialization.
In the full type \(B\) algebra the two-sided trace with these
parameters is \(\sum_C f_C(q)^2\). Indeed the generic algebra is
split semisimple \cite{AK,HR}, so its trace is a sum of products
\(\chi(T_w)\chi(T_{w^{-1}})\) by the matrix trace formula.
The two values coincide since \(w^{-1}\) is of minimum length
in the same signed cycle class. The identity specializes because
both the standard basis multiplication and \eqref{ribbonweight}
are polynomial in \(u_X,u_Y\).

For \(\delta=0\) we have \(T_\tau^2=1\). We use the realization
of the type \(D\) Hecke algebra inside this specialization
\cite[\S3, (3.2)]{HR}, with generators \(T_{s_i}\) and
\(T_\tau T_{s_1}T_\tau\). This is precisely the even subalgebra
for the grading in which only \(T_\tau\) is odd among the
type \(B\) generators, since \(T_\tau\) can be moved to the right.
The reduced words above and their reversals identify \(T_w\)
and \(T_{w^{-1}}\) under this embedding.

The first block \(B_{0,\lambda_r}\) is odd, invertible and commutes
with \(T_w\). Indeed \(\mathcal J_i\) commutes with the earlier generators
\(T_\tau,T_{s_1},\ldots,T_{s_{i-2}}\) for \(i>1\), either by
the braid relations or by the diagonal action in
\cite[Proposition~2.7]{HR}, followed by specialization. All ordinary
generators in the later strings also commute with that first block.
Left multiplication by the first block consequently identifies the
even and odd subspaces and intertwines
\(h\mapsto T_w h T_{w^{-1}}\) on them. The two traces are equal.
Thus, with \(\kappa_\delta=2^{1-\delta}\), both cases give
\begin{equation}\label{sumofsquares}
                    \kappa_\delta N^\delta_\lambda(q)=\sum_C f_C(q)^2 .
\end{equation}

\subsection{Occupied sites and shifts}\label{shifts}

We use the abacus description of partitions \cite[\S2.7]{JK}, \cite[\S\S2.4--2.6]{Fayers}.
Use one copy of \(\ZZ\), called a board, for each color.
On the board for \(\rho\) mark the sites \(\rho_i-i\), \(i\ge1\),
as occupied by beads, taking missing parts to be zero.
The vacant positions in increasing order are \(i-1-\rho'_i\),
\(i\ge1\), by the complementary beta-set identity
\cite[\S2, after Lemma~2.1]{FayersMin}. The vacuum \(\vac\)
is the pair of empty diagrams, with every negative site occupied.
The \emph{energy} of a pair of diagrams is its total number of boxes.
Use these pairs as an orthonormal basis for a bilinear form, so
adjoints are transposes.

For \(y\ne x\) the operator \(e^Z_{yx}\) moves a particle on board
\(Z\) from \(x\) to \(y\) with sign \((-1)^j\), where \(j\) counts
the occupied sites strictly between them. A vacant source or
occupied target gives zero. By the abacus rule
\cite[Lemma~2.7.13]{JK}, \cite[Lemma~1]{Wildon}, adding a ribbon of size \(d\) corresponds
to a move from \(x\) to \(y=x+d\). Indeed, for \(l\) at least
the number of rows of \(\rho\) plus \(d\), translating the finite
beta numbers \(\rho_i+l-i\), \(1\le i\le l\), by \(-l\)
preserves the move and the number of beads crossed. Crossing \(j\) particles moves
the bead from row \(i\) to row \(i-j\), so the ribbon has height
\(j\). Its top row now ends in column \(y+i-j\), giving maximum
content \(y\).

For \(d\ge1\), sites in one residue modulo \(d\) on one board
form a \emph{runner}. Moving beads down by \(d\) until every
site below each bead is occupied packs the runner. Measured in
steps of \(d\), the displacements from the packed positions,
in decreasing order of bead position, form the corresponding
quotient partition \cite[Lemma~2.2 and \S\S2.5--2.6]{Fayers}.
For fixed endpoints the product of ribbon signs along a chain
of additions of size \(d\) is independent of the chain. Apply
\cite[Proposition~3]{Wildon} to the reversed chain on each board.

Starting with \(\vac\), process \(d=\lambda_r,\ldots,\lambda_1\).
If \(m\) is the sum of the parts already processed, apply
\begin{equation}\label{up}
 R_d(m)=\sum_{Z,x}\sigma_Z q^{m+x+d+\epsilon_Z}e^Z_{x+d,x}.
\end{equation}
Only finitely many terms act nontrivially on any given state.
Add the weights at identical states. The exponent is nonnegative
since a diagram of size at most \(m\) occupies every site below
\(-m\). This is the rule
\eqref{ribbonweight} and its final squared norm is
\eqref{sumofsquares}.
\keepblock{8\baselineskip}
\begin{example}\label{onepart}
A single part of size \(n\) in type \(B\) gives
\begin{equation}\label{single}
                 N^1_{(n)}(q)=(1+q^2)\sum_{j=0}^{n-1}q^{2j} ,
\end{equation}
since either board permits exactly the targets \(0,\ldots,n-1\).
The resulting pairs of diagrams are distinct.
\end{example}

\keepblock{6\baselineskip}
\begin{example}\label{ribbonexample}
On the \(Y\) board let the diagram be \((3,1)\), with the other
board empty. The move \(-3\to1\) crosses the occupied site
\(-1\) and leaves the diagram \((3,3,2)\). Its sign from the
ribbon is \(-1\), which cancels \(\sigma_Y=-1\). With \(m=4\) its
weight is \(q^5\), as depicted in Figure~\ref{fig:abacus}.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.58cm,y=.58cm,font=\small]
 \foreach \j/\n in {1/3,2/1}{
   \foreach \i in {1,...,\n}
   \draw[fill=ink!10,draw=ink] (\i-1,1-\j) rectangle ++(1,-1);
 }
 \foreach \i/\j in {2/2,3/2,1/3,2/3}{
   \draw[fill=accent!20,draw=accent] (\i-1,1-\j) rectangle ++(1,-1);
   \pgfmathtruncatemacro{\ct}{\i-\j}
   \node[font=\scriptsize] at (\i-.5,.5-\j) {\(\ct\)};
 }
 \begin{scope}[shift={(15.5,-.8)},x=.90cm,y=.65cm]
   \foreach \j/\lbl in {0/before,-2/after}{
     \draw[black!40] (-5.5,\j)--(3.5,\j);
     \node[left] at (-5.65,\j){\lbl};
     \foreach \i in {-5,...,3}
       \draw[ink,fill=white] (\i,\j) circle (2.4pt);
   }
   \foreach \i in {-5,-4,-3,-1,2} \fill[ink] (\i,0) circle (2.6pt);
   \foreach \i in {-5,-4,-1,1,2} \fill[ink] (\i,-2) circle (2.6pt);
   \foreach \i in {-5,...,3} \node[below=2pt,font=\scriptsize] at (\i,-2){\(\i\)};
   \draw[-{Stealth},accent,thick] (-3,.2) to[bend left=31] node[above]{\(d=4\)} (1,.2);
   \draw[clay,thick] (-1,0) circle (4pt);
   \fill[accent] (1,-2) circle (2.6pt);
 \end{scope}
\end{tikzpicture}
\caption{The added ribbon is shaded green and its entries are contents.
Filled circles are occupied sites. The circled particle gives the
single sign change in the move of Example~\ref{ribbonexample}.}
\label{fig:abacus}
\end{figure}

\subsection{A commutator and the vacuum entry}\label{commute}
Put \(v=\nu\) so \(v^2=q\), and let \(e^Z_{xx}\) be the
projection onto configurations with site \(x\) occupied on board \(Z\).

We use the convention \([j]_v=v^j-v^{-j}\), without dividing by
\(v-v^{-1}\). Set
\begin{equation}\label{unifiedH}
 \eta_X=v^\delta,\qquad \eta_Y=-v^{-\delta},\qquad
 H_h^\delta=\frac{v^{\delta h}+(-1)^h v^{-\delta h}}{[h]_v}.
\end{equation}
For \(k\in\ZZ,\ h\ge1\), define
\[
 A_k(h)=\sum_{Z,x}\eta_Z^h v^{h(2x+k+1)} e^Z_{x+k,x}.
\]
For \(k\ne0\) this is finite on each configuration. For \(k=0\)
sum the occupied negative tail geometrically, initially for real \(v>1\).
The formulas so obtained are rational identities. Transposition sends
\(A_k(h)\) to \(A_{-k}(h)\),
and
\begin{equation}\label{vacrules}
 A_{-k}(h)\vac=0\quad(k>0),\qquad A_0(h)\vac=H_h^\delta\vac .
\end{equation}
In fact \(\sum_{x<0}v^{h(2x+1)}=1/[h]_v\).
With commutator \([P,Q]=PQ-QP\) we have
\begin{equation}\label{torus}
 [A_k(h),A_l(j)]=[hl-jk]_v A_{k+l}(h+j).
\end{equation}
On each board this is the infinite wedge commutator
\cite[(2.15)--(2.17)]{OP}, \cite[(2.8)]{OP2}. In those conventions
the site is \(x+\tfrac12\), the shift index is \(-k\) and the
argument is \(2h\log v\). The geometric sum in \(A_0(h)\)
includes the scalar vacuum correction. Multiplying by the color
factors and summing gives \eqref{torus}, since operators on
different boards commute.

Write \(\av{P}\) for the coefficient of \(\vac\) in \(P\vac\).
From \eqref{up} one has \(R_d(m)=v^{2m+d-1+\delta}A_d(1)\).
Consequently
\begin{equation}\label{unifiedexpect}
 \kappa_\delta N^\delta_\lambda(v^2)=v^{2L_\delta}
 \av{A_{-\lambda_r}(1)\cdots A_{-\lambda_1}(1)
                 A_{\lambda_1}(1)\cdots A_{\lambda_r}(1)} .
\end{equation}

\subsection{Pairings and the Cauchy determinant}\label{algebra}

On a finite interval of sites put both boards in one ordered set,
all sites of \(X\) followed by all sites of \(Y\), increasing on
each board. Use the vector space with orthonormal basis the subsets
of this set. Insertion \(\psi_z^*\) at a colored site \(z\) adds
\(z\) to a subset missing it, with sign \((-1)^a\) if \(a\) members
precede \(z\), and is zero otherwise. Deletion \(\psi_z\) is its
transpose. Thus \(e^Z_{yx}=\psi^*_{(y,Z)}\psi_{(x,Z)}\) for
\(x\ne y\) in the interval. Write \(\av{P}\) for the diagonal
entry of \(P\) at the subset of negative sites.

Write \(\mathbf1_P\) for the indicator of a condition \(P\).
For a colored site \(z=(x,Z)\), the only possibly nonzero
two-letter entries are
\begin{equation}\label{contractions}
 \av{\psi_z^*\psi_w}=\mathbf1_{z=w}\mathbf1_{x<0},
 \qquad
 \av{\psi_w\psi_z^*}=\mathbf1_{z=w}\mathbf1_{x\ge0}.
\end{equation}
By Wick's theorem \cite{Wick} in the form of
\cite[Corollary~IV.6]{Molinari}, the vacuum entry of a product
of an even number of letters is the sum over pairings of the
products of their two-letter entries, with the sign of the
permutation grouping the pairs. The order inside each pair is
retained. To see the vacuum convention, take \(a_z=\psi_z^*\)
for \(x<0\) and \(a_z=\psi_z\) otherwise. Each \(a_z\) annihilates
the reference state. The insertion signs give
\(a_za_w+a_wa_z=0\) and
\(a_za_w^*+a_w^*a_z=\mathbf1_{z=w}\,\mathrm{Id}\).

For a finite ordered index set \(I\) and independent variables \(t_i\),
the Cauchy determinant \cite[(2.7)]{Kratt} gives
\begin{equation}\label{cauchyspecial}
 \det\left(\frac1{qt_i/t_j-1}\right)_{i,j\in I}
  =(q-1)^{-|I|}\prod_{\substack{i<j\\ i,j\in I}}
  \frac{(1-t_j/t_i)^2}{(1-qt_j/t_i)(1-q^{-1}t_j/t_i)} .
\end{equation}
Indeed, in the determinant with entries \(1/(X_i+Y_j)\), take
\(X_i=qt_i\), \(Y_j=-t_j\) and multiply column \(j\) by \(t_j\).
An empty determinant or product equals one.

\subsection{Circular tilings}\label{circle}

A domino covers the endpoints of an edge. The vertices of a
polygon are distinguished, so placements are counted without
identifying rotations or reflections. Let \(\mathcal P_d\)
be the column whose entry in row \(k\ge0\) counts placements of
disjoint dominoes on a \(2d\)-gon leaving \(2k\) vertices uncovered.
The digon has two edges, and the empty polygon has one placement.
For instance, listing entries from row zero upward gives
\(\mathcal P_0=(1)\), \(\mathcal P_1=(2,1)\) and
\(\mathcal P_2=(2,4,1)\). Regard each entry as a count of tokens.

For a column \(p=(p_0,p_1,\ldots)\) with finite support put
\(P_p(Z)=\sum_k p_k Z^k\). Give an uncovered vertex weight \(x\)
and a domino weight one. The resulting weight sum on a labeled
cycle of length \(n\ge2\) is the Lucas polynomial \(\mathcal L_n(x)\).
We use the circular tiling formulas of
\cite[\S2, especially (6)]{ES} with domino weight one. They give
\[
  \mathcal L_0=2,\qquad \mathcal L_1=x,\qquad
  \mathcal L_{n+2}=x\mathcal L_{n+1}+\mathcal L_n,
\]
\[
  \mathcal L_n(x)=
   \sum_{a=0}^{\lfloor n/2\rfloor}
   \frac{n}{n-a}\binom{n-a}{a}x^{n-2a}\quad(n\ge1).
\]
For \(d>0\) we have \(P_{\mathcal P_d}(x^2)=\mathcal L_{2d}(x)\).
Taking \(a=d-k\) gives the entry in row \(k\) of \(\mathcal P_d\)
as
\begin{equation}\label{domcount}
             \frac{2d}{d+k}\binom{d+k}{2k}\qquad(0\le k\le d).
\end{equation}
At \(x=\nu-\nu^{-1}\) the recurrence has roots \(\nu\)
and \(-\nu^{-1}\). With \(q=\nu^2\) the initial values give
\begin{equation}\label{lucasspecial}
 P_{\mathcal P_d}(q+q^{-1}-2)=q^d+q^{-d}\qquad(d>0).
\end{equation}
The empty polygon is counted separately, with
\(P_{\mathcal P_0}=1\).

\subsection{Integer parameters and lattice points}\label{lattice}
We write \(O_r\) when the implied constant may depend on \(r\) alone.
A \emph{proper generalized arithmetic progression} of rank \(s\)
is a set of integers
\begin{equation}\label{gapdef}
 \left\{ a+\sum_{i=1}^{s} b_i z_i :
           z_i\in\ZZ,\ 0\le z_i\le u_i\right\},
 \qquad a,b_i\in\ZZ,\quad u_i\in\NN,
\end{equation}
in which distinct parameter tuples have distinct values. Rank zero
gives a singleton. After deleting parameters with \(u_i=0\), we
may take every step positive by reversing parameters as needed.
Different progressions may overlap.

For positive integer weights, the number of nonnegative integral
solutions of a weighted sum equation is a one-dimensional vector
partition function. It is quasipolynomial on the nonnegative part of the lattice
generated by the weights
\cite[Theorem~1]{Sturmfels}, meaning polynomial on each residue
class for a suitable period. One divides the weights and right
side by their common divisor on that lattice. We give the
uniform estimates needed here in Section~\ref{giantblock}.

We use two facts about real and integral geometry.
A finite collection of polynomial sign conditions in the plane
admits a decomposition into points, graphs and regions between graphs
over intervals or points on the first axis
\cite[Theorem~5.6]{BPR}. Section~\ref{bands} explains the additional
cuts that control curvature and the number of pieces.
For a full lattice \(\Lambda\) in a Euclidean space of dimension \(p\), there
is a basis \(b_1,\ldots,b_p\) satisfying
\begin{equation}\label{defect}
 \prod_i\|b_i\|\ \le\ 2^{p(p-1)/4}\operatorname{covol}(\Lambda),
 \qquad \Lambda=\sum_i\ZZ b_i ,
\end{equation}
where the covolume is the volume of a fundamental parallelepiped
\cite[Proposition~1.6, (1.8), and \S1, (1.15)]{LLL}. This applies to any positive
definite inner product by an isometry.

\section{Two criteria for positivity}\label{partstests}

\subsection{Cycles and labeled flows}

Both criteria use the same ordered list of demands. Distinguish
equal parts by their positions and put
\begin{equation}\label{demands}
  (d_1,\ldots,d_{2r})=
    (-\lambda_r,\ldots,-\lambda_1,\lambda_1,\ldots,\lambda_r),
  \qquad L_B=\sum_{i=1}^r(2i-1)\lambda_i .
\end{equation}
A \emph{cycle object} consists of a permutation \(\pi\) of
\(\{1,\ldots,2r\}\), a bit \(b_C\in\{0,1\}\) on each cycle \(C\),
and integer sites \(x_i\in\ZZ\) satisfying
\begin{equation}\label{slot}
 x_{\pi(i)}=x_i+d_i,\qquad
 x_{\pi(i)}\ge0\ \Longleftrightarrow\ i>\pi(i).
\end{equation}
Call the bit of a cycle the color of its indices. An edge
\(i\to\pi(i)\) is a \emph{descent} if \(i>\pi(i)\) and an
\emph{ascent} if \(i<\pi(i)\).
Let \(e(C)\) count the descents in \(C\). The sign and cost of an
object \(\mathcal O\) are
\begin{equation}\label{signcost}
 \operatorname{sgn}(\mathcal O)=
 \prod_C(-1)^{e(C)-1+|C|b_C},\qquad
 J(\mathcal O)=L_B+\sum_i x_i+\delta\sum_C|C|b_C .
\end{equation}
Here \(|C|\) is the number of indices in the cycle. Its factor in
the product defines the sign of \(C\) in this model.

A \emph{flow} \(f\) assigns a nonnegative integer \(f_{ij}\) to
each arrow \(i\to j\) with \(1\le i<j\le2r\), with inflow minus
outflow \(d_i\) at vertex \(i\). Delete zero arrows and take components ignoring
orientation. In a component \(C\) write \(h_C\) for the number
of vertices and \(e_C\) for the number of remaining arrows. In
type \(D\) discard a flow if any \(h_C\) is odd.
An arrow of flow \(m>0\) receives a label from
\(1-m,3-m,\ldots,m-1\). Each component of size \(h\) receives
one additional label. In types \(B,C\) its choices are
\[
 \{-h/2,h/2\}\quad(h\ \text{even}),\qquad
 \{-(h-1)/2,\ldots,(h-1)/2\}\quad(h\ \text{odd}),
\]
with step one in the second set. In type \(D\) the label is zero
in either of two colors, with the color fixed on the component
containing vertex \(1\). The total of a labeling is the sum of
its arrow and component labels, each taken once.

To form the \emph{flow column}, start with zero in every row.
For each labeling with total \(d\ge0\),
add \(\mathcal P_d\) with its row \(k\) placed in row
\(k+j(f)\), where
\[
                  j(f)=\sum_C(e_C-\lfloor h_C/2\rfloor).
\]
Ignore negative totals. All columns have implicit trailing zeros.

\begin{theorem}\label{criteria}
A partition is positive if and only if there
exists a cost-preserving injection from its negative cycle objects
into its positive cycle objects. Equivalently, it is positive if
and only if its flow column is a sum of unshifted columns
\(\mathcal P_d\) with nonnegative integer multiplicities.
\end{theorem}

\subsection{Matching at a fixed cost}\label{cyclecount}

First consider the sites in \eqref{slot}. On each cycle \(C\)
the demands sum to zero, so both signs occur and there are no fixed
points. The sites are translates of any one of them. At the least
index \(a\) of \(C\) the incoming edge is a descent and the outgoing
edge is an ascent. At the greatest index \(b\) the reverse holds.
Consequently
\[
          0\le x_a<|d_a|,\qquad -d_b\le x_b<0.
\]
Each sign condition in \eqref{slot} cuts out a half-line for
\(x_a\), so the possible integers form an interval, possibly empty,
of size at most \(\min(|d_a|,d_b)=\min_{i\in C}|d_i|\).
Moreover the difference between any two sites is at most
\(\sum_{i\in C,\,d_i>0}d_i\le n\) in absolute value. Since the
sites include both a negative and a nonnegative integer, all lie
in \([-n,n-1]\).

For a Laurent polynomial \(P\) let \([q^j]P\) denote its coefficient
at \(q^j\). The following identity keeps all choices of the bits,
also in type \(D\).
\begin{lemma}\label{excesslemma}
For each integer \(j\),
\begin{equation}\label{signedexcess}
 \sum_{\mathcal O:\,J(\mathcal O)=j}\operatorname{sgn}(\mathcal O)
       =\kappa_\delta [q^j]N^\delta_\lambda(q).
\end{equation}
\end{lemma}
\begin{proof}
Take the squared norm in \eqref{sumofsquares} using \eqref{up}.
Read the product of the transposed moves and the original moves
from left to right. Its displacements are precisely
\(d_1,\ldots,d_{2r}\). We may restrict the boards to \([-n,n-1]\).
In a configuration of energy at most \(n\), every site below that
interval is occupied and every site above it is empty. A nonzero
path in the product has energy at most \(n\) throughout, so each
changed site lies in the interval. The preceding bound shows that
this interval also contains all solutions of \eqref{slot}.

Choose a source \(x_i\) and a color bit \(b_i\) in each factor.
Writing the bit for its color, the exterior letters are
\(\psi^*_{(x_i+d_i,b_i)}\psi_{(x_i,b_i)}\).
In both a move and its transpose the exponent uses the higher
site \(x_i+\max(d_i,0)\). The two copies of the prefix sizes give
\(2\sum_{i=1}^r\sum_{j>i}\lambda_j=L_B-n\), and the positive
displacements total \(n\). Hence the scalar factor is
\[
       (-1)^{\sum_i(1-b_i)}q^{L_B+\sum_i(x_i+\delta b_i)} .
\]
In the Wick expansion of Section~\ref{algebra}, pair insertion
\(i\) with deletion \(\pi(i)\). By \eqref{contractions},
the two sites must coincide, including their color. If the insertion
comes first the site must be negative, and otherwise it must be
nonnegative. This gives exactly \eqref{slot}, with one bit per
cycle. Permuting the deletions and then reversing the pairs in
which the deletion originally came first gives the total sign
\[
 \operatorname{sgn}(\pi)(-1)^{\sum_C e(C)+\sum_i(1-b_i)}
 =\prod_C(-1)^{e(C)-1+|C|b_C}.
\]
The scalar exponent is \(J(\mathcal O)\), proving the identity.
\end{proof}

\begin{proof}[Proof of the matching assertion in Theorem~\ref{criteria}]
At each cost the left side of \eqref{signedexcess} is the number
of positive objects minus the number of negative ones. The sets
are finite and \(\kappa_\delta>0\), so an injection from the
negative objects to the positive objects exists at every cost
exactly when every coefficient is nonnegative.
\end{proof}

\begin{example}\label{exonecycle}
For \(\lambda=(n)\) the only order is \((1\,2)\).
The sites are \(u,u-n\) with \(0\le u<n\), the sign is positive,
and \(J=2(u+b_C)\) in type \(B\). The two choices of bit recover
\eqref{single}. For \(n=3\) the costs are \(0,2,4\) and \(2,4,6\),
so \(N^1_{(3)}=1+2q^2+2q^4+q^6\).
\end{example}

\subsection{From cycles to integral flows}\label{flowrule}

The balance equations give
\[
       \sum_{i<j}(j-i)f_{ij}=\sum_i i d_i=L_B .
\]
Thus there are finitely many flows. No vertex is isolated, so in
each component \(e_C\ge h_C-1\ge\lfloor h_C/2\rfloor\) and
\(j(f)\ge0\). Put
\[
 z=q+q^{-1}-2,\qquad S_m(q)=\sum_{a=0}^{m-1}q^{m-1-2a},
 \qquad
 B_h^\delta(q)=
 \begin{cases}
 q^{\delta h/2}+q^{-\delta h/2}& h\ \text{even},\\
 \displaystyle\sum_{a=-(h-1)/2}^{(h-1)/2}q^a
          & h\ \text{odd},\ \delta=1,\\
 0        & h\ \text{odd},\ \delta=0 .
 \end{cases}
\]
The polynomials \(S_m\) and \(B_h^\delta\) record the arrow and
component labels, with both colors still allowed on every component
of type \(D\).

\begin{lemma}\label{flowformula}
For the flows with demands \eqref{demands},
\begin{equation}\label{flowexpansion}
 \kappa_\delta q^{-L_\delta}N^\delta_\lambda(q)
  =\sum_f z^{j(f)}
    \prod_{i<j:\,f_{ij}>0} S_{f_{ij}}(q)
    \prod_C B_{h_C}^\delta(q).
\end{equation}
\end{lemma}
\begin{proof}
Use variables \(t_1,\ldots,t_{2r}\). All monomials of total
degree zero in these variables are uniquely expressible in the
independent ratios \(t_{i+1}/t_i\). Expand the entries of
\eqref{cauchyspecial} in the formal power series ring
\(\mathbb Q(q)[[t_2/t_1,\ldots,t_{2r}/t_{2r-1}]]\).
This gives
\[
 M_{ij}=\frac{1}{qt_i/t_j-1}=
 \begin{cases}
 \displaystyle\sum_{s<0}(qt_i/t_j)^s & i<j,\\
 (q-1)^{-1} & i=j,\\
 \displaystyle-\sum_{s\ge0}(qt_i/t_j)^s & i>j .
 \end{cases}
\]
Write \(\mathbf t^{\mathbf d}=\prod_i t_i^{d_i}\) and denote
coefficient extraction by \([\mathbf t^{\mathbf d}]\).
The exponent of \(t_{i+1}/t_i\) in this monomial is
\(-\sum_{l\le i}d_l\), so each requested coefficient is a finite
sum. For an assignment \(\mathbf b=(b_1,\ldots,b_{2r})\) of bits
put \(I_a=\{i:b_i=a\}\) and \(M_I=(M_{ij})_{i,j\in I}\). We claim
\begin{equation}\label{detflow}
 \kappa_\delta q^{-L_\delta}N^\delta_\lambda(q)
 =[\mathbf t^{\mathbf d}]\,
 q^{(1-\delta)r}\sum_{\mathbf b\in\{0,1\}^{2r}}
 \left(\prod_i(-1)^{1-b_i}q^{\delta b_i}\right)
 \prod_{a=0}^1\det M_{I_a}.
\end{equation}
Indeed, each pair of determinant terms specifies a permutation
\(\pi\) preserving the bits. A fixed point cannot occur in a
contributing term since its variable would have exponent zero.
Write \(s_i\) for the exponent chosen in row \(i\). The coefficient
condition is \(s_i-s_{\pi^{-1}(i)}=d_i\). Setting
\(x_{\pi(i)}=s_i\) now gives both conditions in \eqref{slot}.
The factors below the diagonal supply one minus sign per descent.
Together with the determinant signs and the scalar signs this is
the sign in \eqref{signcost}. The factor \(q^{(1-\delta)r}\)
accounts for \(L_B-L_\delta\), proving \eqref{detflow} by
\eqref{signedexcess}.

Apply \eqref{cauchyspecial}. For \(u=t_j/t_i,\ i<j\), each pair
of indices of the same color gives the factor
\[
 \frac{(1-u)^2}{(1-qu)(1-q^{-1}u)}
 =1+\frac{zu}{(1-qu)(1-q^{-1}u)}
 =1+z\sum_{m\ge1}S_m(q)u^m .
\]
Choosing the exponent \(m\) puts flow \(m\) on \(i\to j\).
Coefficient extraction imposes precisely the vertex demands.
An assignment contributes to a given flow exactly when its bits
are constant on each component. Summing colors on a component of size \(h\) gives
\((q^{\delta h}+(-1)^h)/(q-1)^h\) before the global factor
\(q^{(1-\delta)r}\). In type \(D\) every odd component therefore
kills its term. For the remaining terms distribute the global
factor over the components to get
\[
 q^{(1-\delta)h/2}\frac{q^{\delta h}+(-1)^h}{(q-1)^h}
       = z^{-\lfloor h/2\rfloor} B_h^\delta(q).
\]
This follows by \(z=(q-1)^2/q\) and, for odd \(h\) in types
\(B,C\), the finite geometric sum. Each positive arrow supplies
one \(z\), leaving the exponent \(j(f)\) in \eqref{flowexpansion}.
\end{proof}

\subsection{Reading the coefficients from polygons}\label{dominoes}

\begin{proof}[Proof of the flow assertion in Theorem~\ref{criteria}]
In Lemma~\ref{flowformula} the arrow labels give the exponents
of \(S_m\) and the component labels those of \(B_h^\delta\).
The fixed color in type \(D\) divides by \(\kappa_0=2\).
Negating all labels pairs positive and negative totals with
the same multiplicity. By \eqref{lucasspecial}, opposite nonzero totals contribute
\(q^d+q^{-d}\) per pair and zero totals contribute individually.
Moving a column up \(j(f)\) rows multiplies its polynomial by
\(Z^{j(f)}\). Thus the flow column \(p\) satisfies
\[
       P_p(q+q^{-1}-2)=q^{-L_\delta}N^\delta_\lambda(q).
\]
The left side is invariant under \(q\mapsto q^{-1}\). The right
side has no exponents below \(-L_\delta\), so it has none above
\(L_\delta\) either. Grouping opposite powers gives the identity
of integer columns
\begin{equation}\label{column}
 p=\sum_{d=0}^{L_\delta}
       \bigl([q^{L_\delta+d}]N^\delta_\lambda(q)\bigr)\mathcal P_d .
\end{equation}
Indeed substitution of \(Z=q+q^{-1}-2\) is injective on polynomials
in \(Z\), since it sends the degree to the largest Laurent exponent.
Each \(\mathcal P_d\) has entry \(1\) in row \(d\) and zeros
above it, so the expansion is unique. Its coefficients are all
nonnegative exactly when \(N^\delta_\lambda\) has nonnegative
coefficients.
\end{proof}

In particular, the coefficients are symmetric about \(L_\delta\).
One can read off the multiplicities in \eqref{column} by
\eqref{domcount}. At each step subtract one unshifted \(\mathcal P_d\) for every token in
the current highest nonzero row \(d\). A negative entry precludes
a decomposition.

\keepblock{15\baselineskip}
\begin{example}\label{smallflow}
For \((1,1)\) in type \(B\), the demands are
\((-1,-1,1,1)\). Write \((a,b,c)=(f_{12},f_{13},f_{23})\).
Then \(f_{14}=1-a-b,\ f_{24}=1+a-c,\ f_{34}=b+c-1\).
Let \(S\) shift a column up one row. The five possibilities are
\[
\begin{array}{c|l}
 (a,b,c)&\text{rows contributed by each flow}\\\hline
 (0,0,1),(0,1,0)&\mathcal P_2+2\mathcal P_0\\
 (0,1,1),(1,0,1)&S\mathcal P_2\\
 (1,0,2)&S(\mathcal P_3+\mathcal P_1)
\end{array}
\]
The first two flows each have
two components with labels \(\pm1\). For the other three the
single component has label \(\pm2\), and only the last flow has
an arrow with a nonzero label, namely \(\pm1\) on \(2\to3\).
The sum is \((8,16,20,8,1)\).
Subtracting \(\mathcal P_4\) leaves \(6\mathcal P_0\), so
\(N^1_{(1,1)}=q^8+6q^4+1\). Figure~\ref{fig:domino}
shows the two polygon sizes arising from the last flow.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \foreach \i/\d in {1/-1,2/-1,3/1,4/1}{
   \node[circle,fill=ink!9,draw=ink,minimum size=6mm,inner sep=1pt] (p\i) at (1.5*\i,0) {\(\i\)};
   \node[below=2.5pt of p\i] {\(\d\)};
 }
 \draw[->,ink,thick] (p1)--node[above]{\(1\)}(p2);
 \draw[->,accent,very thick] (p2)--node[above]{\(2\)}(p3);
 \draw[->,ink,thick] (p3)--node[above]{\(1\)}(p4);
 \node[above] at (3.75,.74){\(j(f)=3-2=1\)};
 \node[below] at (3.75,-.95){arrow labels \(0,\pm1,0\)};
 \begin{scope}[shift={(8.65,0)}]
   \foreach \i in {0,...,5}\coordinate (v\i) at (60*\i:.87);
   \draw[ink] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
   \draw[accent,line width=2.8pt] (v1)--(v2) (v3)--(v4);
   \foreach \i in {1,...,4}\fill[accent] (v\i)circle (2.5pt);
   \foreach \i in {0,5}\draw[clay,thick,fill=white] (v\i)circle (2.3pt);
   \node at (0,0){\(\mathcal P_3\)};
   \node[below] at (0,-.95){row \(1+1=2\)};
 \end{scope}
 \begin{scope}[shift={(11.6,0)}]
   \draw[ink] (0,0)ellipse (.78 and .64);
   \draw[accent,line width=2.8pt] (.78,0)arc (0:180:.78 and .64);
   \fill[accent] (.78,0)circle (2.5pt) (-.78,0)circle (2.5pt);
   \node at (0,0){\(\mathcal P_1\)};
   \node[below] at (0,-.95){row \(0+1=1\)};
 \end{scope}
\end{tikzpicture}
\caption{The last flow for \((1,1)\). Its demands appear beneath
the vertices. The component label \(2\) and middle arrow labels
\(1,-1\) give the two polygons shown. Green edges are selected
dominoes. Each pictured placement contributes one token.}
\label{fig:domino}
\end{figure}

\begin{example}\label{matchnegative}
Consider \(\lambda=(2,1,1)\) in type \(B\), so \(L_B=10\).
To obtain the table below, process the vertices in order. At
vertex \(i\), distribute \(\sum_{a<i}f_{ai}-d_i\) among its
outgoing arrows in all ways, omitting a negative remainder and
requiring zero at the final vertex. Group the resulting columns
by their component sizes. For instance, the two flows with three
components match equal lengths, with the two unit lengths paired
in either order.
\begin{center}
\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{cr|rrrrrrrrrrr}
\toprule
sizes&flows&0&1&2&3&4&5&6&7&8&9&10\\
\midrule
\(2+2+2\)&2 &32&64&48&16&2&0&0&0&0&0&0\\
\(4+2\)&19 &0&160&520&560&270&60&5&0&0&0&0\\
\(3+3\)&4 &0&0&81&108&54&12&1&0&0&0&0\\
\(6\)&65 &0&0&320&2016&3972&3932&2269&800&170&20&1\\
\midrule
total&90&32&224&969&2700&4298&4004&2275&800&170&20&1\\
\bottomrule
\end{tabular}
\end{center}
One \(\mathcal P_{10}\) leaves \((30,124,144,60,8)\).
The eight required copies of \(\mathcal P_4\) use \(8\cdot8\)
tokens in row three. The deficit \(60-64=-4\) is precisely the
coefficient of \(q^{10-3}=q^7\). In full, the column equals
\[
 \mathcal P_{10}+8\mathcal P_4-4\mathcal P_3
            +8\mathcal P_2+6\mathcal P_0 .
\]

\keepblock{11\baselineskip}
The cycle description locates four negative objects at that cost.
For \((2,1,1)\), the demands are \((-1,-1,-2,2,1,1)\).
Consider the two cycles with supports \(\{1,2,4\}\) and
\(\{3,5,6\}\). Each has two cyclic orders. The sites in each row
are listed in the displayed order, and the last entry is the sum
of the sites before the bit is included.
\[
\begin{array}{c|r|c|r}
 C&e(C)&(x_i)_{i\in C}&\sum x_i\\\hline
 (1\,2\,4)&1&(0,-1,-2)&-3\\
 (1\,4\,2)&2&(0,-1,1)&0\\
 (3\,5\,6)&1&(0,-2,-1)&-3\\
 (3\,6\,5)&2&(1,-1,0)&0
\end{array}
\]
Each site list is forced by \eqref{slot}. With both bits zero
the first and third rows together cost \(10-3-3=4\).
Starting from this choice, each reversal of cyclic order and
each change of bit adds three and reverses the sign. These objects therefore contribute
\(q^4(1-q^3)^4\). Their contribution at cost seven is \(-4\),
equal to the entire signed excess at that cost.
\end{example}

\keepblock{20\baselineskip}
\begin{example}\label{twotypes}
For a comparison in rank six the table gives the even coefficients
through the respective symmetry centers. A dash denotes a degree
above the center.
\begin{center}
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{c c|rrrrrrrrrrr}
\toprule
 \(\lambda\)&type&\(q^0\)&\(q^2\)&\(q^4\)&\(q^6\)&\(q^8\)&\(q^{10}\)&
 \(q^{12}\)&\(q^{14}\)&\(q^{16}\)&\(q^{18}\)&\(q^{20}\)\\
\midrule
 \((3,1,1,1)\)&\(B\)&1&0&0&0&16&0&34&8&69&32&--\\
 &\(D\)&1&0&0&11&15&\(-6\)&36&30&--&--&--\\
 \((2,2,1,1)\)&\(B\)&1&0&0&0&6&8&16&28&29&60&88\\
 &\(D\)&1&0&0&4&2&16&8&12&42&--&--\\
\bottomrule
\end{tabular}
\end{center}
The only nonzero odd coefficients up to the center are those in
the third row, namely \(-8,-8,-16,-32\) at degrees \(11,13,17,19\).
For the first example use \eqref{up} with three successive
single boxes followed by a ribbon of size three. For the second,
apply \(R_1\) twice followed by \(R_2\) twice. The arguments \(m\)
in \eqref{up} are respectively
\(0,1,2,3\) and \(0,1,2,4\). In type \(D\) set \(\epsilon_X=0\), retain both boards and divide the final sum of squares by two.
The first partition is positive only in types \(B,C\) and the
second only in type \(D\).
\end{example}

\section{Parity, strong decrease and small partitions}\label{three}

\subsection{A necessary parity condition}\label{norms}

\begin{lemma}\label{separate}
If \(N^\delta_\lambda\) is coefficientwise nonnegative, all its
odd-degree coefficients vanish.
\end{lemma}

\begin{proof}
For this proof use a Hermitian norm on the configuration basis.
Specialize \(v\) to the unit circle and set \(X_d=A_d(1)\) for \(d>0\).
Let \(Y_d\) denote its Hermitian adjoint. All shifts defining
these two operators are nonzero, so the specialization involves
no diagonal denominator. In the signed move commutator, the only
surviving terms are pairs of reverse edges. Their weights multiply
to one. Thus
\[
 Y_dX_d-X_dY_d=2d\,\mathrm{Id},
 \qquad
 \sum_x\left(\mathbf1_{x\ {\rm occupied}}-
             \mathbf1_{x+d\ {\rm occupied}}\right)=d
\]
on each board for the sum on the right. For a finite vector \(f\)
and \(u\ge1\) it follows that
\begin{equation}\label{normformula}
 \|X_d^u f\|^2
  =\sum_{j=0}^u\binom uj^2(u-j)!(2d)^{u-j}\|Y_d^j f\|^2 .
\end{equation}
Indeed in \(Y_d^u X_d^u\) choose \(u-j\) letters of each kind to
pair and a bijection between them. Commuting the rightmost remaining
\(Y_d\) first either moves it past all \(X_d\)'s or pairs it with
one specified \(X_d\). This proves the expansion with \(X_d^jY_d^j\)
left over.

Apply the \(j=0\) bound successively to the groups of equal
parts, writing \(u_d\) for the multiplicity of \(d\). The scalars
relating \(R_d(m)\) to \(X_d\) have modulus one. Consequently
\[
 \sum_C |f_C(v^2)|^2
       \ \ge\ \prod_{d:u_d>0}(2d)^{u_d}u_d!
       \ =\ \kappa_\delta N^\delta_\lambda(1).
\]
For the equality, take \(v=1\). Then \(Y_d\) commutes with every
earlier \(X_b\) for \(b<d\), since the two orders of the net
nonzero shift \(b-d\) have the same weight. It kills the vacuum,
so every \(j>0\) term is zero. At \(v=\mathrm i\) the left side is
\(\kappa_\delta N^\delta_\lambda(-1)\) by \eqref{sumofsquares}
and the reality of the coefficients. Consequently
\[
 \sum_{j\ {\rm odd}}[q^j]N^\delta_\lambda(q)
   =\tfrac12\bigl(N^\delta_\lambda(1)-N^\delta_\lambda(-1)\bigr)\le0 .
\]
If the coefficients are all nonnegative, every summand vanishes.
\end{proof}

The norm bound and equality at \(v=1\) hold for any partition
processed in weakly increasing order, including tails that by themselves do not index a
class in type \(D\). The lemma gives an obstruction in both types. It need not decide
positivity even if all exponents are even. The type \(D\) example
in Example~\ref{twotypes} above has a negative coefficient in
degree \(10\).

\subsection{Strong decrease with multiplicities}

\begin{proposition}\label{strictblocks}
Write the distinct lengths in increasing order as \(b_1<\cdots<b_s\)
and their multiplicities as \(u_i\). If
\[
                  b_i>\sum_{j<i}u_j b_j\qquad(1\le i\le s),
\]
then \(N^\delta_\lambda\) has nonnegative coefficients in either
admissible type. This includes every rectangle and every two-part
partition.
\end{proposition}
When all \(u_i=1\), the hypothesis is the strong decrease
condition used for ordinary sign classes in
\cite[Proposition~3]{Olsson}. Here multiplicities are allowed
and two diagrams evolve simultaneously.

\begin{proof}
Consider the moves of any one length \(b_i\) and split each color
into arithmetic progressions of step \(b_i\), the runners of
the \(b_i\)-abacus \cite[\S\S2.4--2.5 and Lemma~2.2]{Fayers}. Before this group of
moves, the energy is below \(b_i\). On each progression the occupied
sites form an initial segment, since an allowed downward move of
length \(b_i\) would produce negative energy. The net count on that
progression, measured relative to the empty configuration, determines
this segment uniquely and is preserved by the group of moves.
Thus the configuration after the group determines the one before it.
Working backwards determines all group boundaries. The number of
uses of an edge \(x\to x+b_i\) equals the increase of the count on
\(x+b_i,x+2b_i,\ldots\). The endpoint exponents are therefore fixed,
as is the sum of the prefix exponents in \eqref{up}. Every final
coefficient is an integer times a single monomial. Squaring and
dividing by \(\kappa_\delta\) proves the claim.
\end{proof}

\begin{example}
For \((10,4,4,1)\), the successive comparisons are \(4>1\)
and \(10>2\cdot4+1\). Thus the partition is positive in all
three types. The condition is sufficient only. For example,
\((5,3,3)\) fails the inequality since \(5<6\) but is positive by the next theorem.
\end{example}

\subsection{One, two and three parts}
Here and below we suppress the superscript in \(N_\lambda=N^1_\lambda\).

\begin{theorem}\label{small}
Every one- or two-part partition in the allowed types is positive.
In types \(B,C\), let \(a\ge b\ge c>0\) and \(d=a-b\). Then
\[
  N_{(a,b,c)}\in\NN[q]\quad\Longleftrightarrow\quad
                   d\text{ is even}\ \text{or}\ d>c .
\]
If the test fails, the first negative coefficient occurs in degree
\(2a+2c+d=(a+b+c)+c+2d\). Its value is \(-2\) for \(b>c\)
and \(-4\) for \(b=c\).
\end{theorem}

The one-part formula is \eqref{single}. For later use we also
record the two-part polynomial. Put \(t=q^2\) and
\(I_j(t)=\sum_{i=0}^{j-1}t^i,\ Q_j(t)=(1+t)I_j(t)\). For
\(a\ge b\ge1\),
\begin{equation}\label{Dtwo}
\begin{aligned}
 N^1_{(a,b)}&=(1+\mathbf1_{a=b})t^b Q_a(t)Q_b(t)
                   +(1-t^a)(1-t^b)Q_b(t^2),\\
 N^0_{(a,b)}&=2(1+\mathbf1_{a=b})t^b I_a(t)I_b(t)
                   +(1-t^a)(1-t^b)I_b(t^2).
\end{aligned}
\end{equation}
In \eqref{unifiedexpect} commute the two middle letters and then
move their zero-shift commutator to the right. The commutator
contribution to the vacuum entry is
\([2a]_v[2b]_v((H_2^\delta)^2+[4b]_vH_4^\delta)\).
The swapped term is the bilinear square of
\(A_{-a}(1)A_b(1)\vac\), namely
\(\mathbf1_{a=b}[2b]_v^2(H_2^\delta)^2\). Multiplying their sum by
\(v^{2L_\delta}/\kappa_\delta\) gives \eqref{Dtwo}. In small ranks
outside the type \(D\) convention the second expression is an
auxiliary polynomial. A direct path argument proves positivity
without expanding its alternating factors. All path exponents
in this section include the prefix factors \(q^m\) from \eqref{up}.

\begin{example}
In type \(D_4\), \(\lambda=(3,1)\) gives
\(1+t+2t^2+t^3+t^4\), whereas the same lengths in \(B_4\)
give \(1+4t^2+2t^3+4t^4+t^6\). Both satisfy Proposition~\ref{strictblocks}.
For \((2,2)\) the indicator in \eqref{Dtwo} is one. In type
\(D_4\) this gives
\[
 4t^2(1+t)^2+(1-t^2)^2(1+t^2)
      =1+3t^2+8t^3+3t^4+t^6 .
\]
Its leading \(q\)-degree is \(12=2L_0\), since \(L_0=2+3\cdot2-2\).
\end{example}

\subsection{Two moves and a repeated largest part}
In a path of successive moves of lengths \(c,b\), \(b\ge c\),
the first upper endpoint is \(x\in[0,c-1]\), leaving a hole at \(x-c\).
If both changes survive separately in the final state, there are two
holes and two nonnegative particles. With different colors the
matching is forced. In one color, for holes \(i<j\) and particles
\(u<z\), the matching using \(i\) to \(z\) has strictly larger
longest move than the other matching. Thus the lengths determine
the matching. If \(b=c\), the two orders of disjoint moves have equal
weight and sign, since their site operators commute. Otherwise the
order is prescribed.

If only one hole and one particle survive, the moves must have used
the same color. Either the second move starts at \(x\), with upper
endpoint \(x+b\), or it ends at the hole \(x-c\), with starting site
\(x-c-b\). We call these the top and bottom continuations, respectively.
Their final holes lie in the disjoint intervals \([-c,-1]\) and
\([-b-c,-b-1]\). Each hole determines the path. This proves that
every two-move coefficient is an integer times one monomial. Its
square dominates the sum of squares of the individual paths, as all
paths to the same state have equal sign. In particular the two-part
assertion holds.

For the remainder of the proof work in type \(B\), which also
covers type \(C\). For \(a=b\) Proposition~\ref{strictblocks}
already gives positivity, since the lengths are \(a,a,c\)
with \(c<a\), or all three lengths coincide.

\subsection{Separating the interference term}
Assume now \(a>b\ge c\). Put
\[
 d=a-b,\qquad f=c-d,\qquad L=a+3b+5c,\qquad
 S_2=R_b(c)R_c(0)\vac,\qquad R=R_a(b+c).
\]
Let \(U\) denote the following polynomial. For each intermediate
state in \(S_2\) and each allowed last upward move, square the product
of the state's coefficient and the move weight and sum. Define \(D\)
in the same way with the last move \emph{downward}, using \(R^*\).
A downward move has the same exponent \(b+c+z+\epsilon_Z\) as its
reverse, where \(z\) is the upper endpoint. Both \(U,D\) have only
even powers and nonnegative coefficients. Set \(K=\|R^*S_2\|^2\),
where the notation means the bilinear square, with terms leading
to the same state combined before squaring. We have
\begin{equation}\label{UDK}
                 N_{(a,b,c)}=U-D+K .
\end{equation}
Indeed \(R^*R-RR^*\) is diagonal by \eqref{torus}, and its diagonal
entries are the sums of the squared upward weights minus the sums
of the squared downward weights. For a fixed starting state distinct
allowed moves give distinct end states. If \(f<0\) no downward move
is possible by energy, so \(N=U\). This proves the case \(d>c\).

Suppose \(0<d\le c\). Define
\[
 P_j(z)=(1+z)\sum_{i=0}^{j-1}z^i\quad(j\ge1),\qquad P_0(z)=1,
 \qquad X=q^{2b+d},\quad Y=q^{2c+d}.
\]
In the next formulas \(X,Y\) denote monomials, with colors specified
by \(\epsilon=0,1\). Then
\begin{equation}\label{K}
 K=q^{2a}(1-X)^2(1-Y)^2P_f(q^6).
\end{equation}
To prove this, in the normalized operators of \eqref{unifiedexpect} we get
\[
 A_{-a}(1)A_b(1)A_c(1)\vac
 =[a+b]_v[2c+d]_v A_f(3)\vac.
\]
This uses \eqref{torus} twice, since both \(A_{-a}(1)A_c(1)\vac\)
and \(A_{-d}(2)\vac\) vanish. For \(f>0\) the squared norm of
\(A_f(3)\vac\) is \(v^{-6f}P_f(v^{12})\) by the two choices of color
and upper endpoints \(0,\ldots,f-1\). For \(f=0\) the squared norm
is \((H_3^1)^2=1\). Multiplying by \(v^{2L}\) gives \eqref{K}, since
\(2L-2(a+b)-2(2c+d)-6f=4a\).

If \(d\) is odd, \(X\) and \(Y\) both have odd degree. All the odd
terms of \eqref{K} come from
\(-2(X+Y+X^2Y+XY^2)\) times its even prefactor. The first such
degree is \(2a+2c+d\). Its coefficient is \(-2\) if \(b>c\)
and \(-4\) if \(b=c\), since \(P_f\) has constant term one and
\(X=Y\) exactly when \(b=c\). Up to this degree every even coefficient
must also be checked for the assertion about the \emph{first}
negative coefficient. We do this next.

\subsection{All possible downward moves}
For \(f>0\) we claim
\begin{equation}\label{Dpositive}
 D=q^{2a} P_f(q^6)
       \bigl(1+X^2+Y^2+X^2Y^2+2\mathbf{1}_{b=c}XY\bigr).
\end{equation}
A downward move requires both earlier moves in the same color, since
a single one of them has energy less than \(a\). The following table
lists the upper endpoints \(x,y\) of the first and second moves and
the upper endpoint \(z\) of the downward move. The remaining particle
is at \(u\), \(0\le u<f\), and the remaining hole is at \(u-f\).
The last column is the unsigned monomial with the common factor
\(q^{a+3u+3\epsilon}\) removed.
\[
\begin{array}{c|ccc|c}
 & x & y & z & \text{factor}\\ \hline
 \text{bottom} &u&u-c&u-f&1\\
 \text{top} &u+d&u+d+b&u+d+b&XY\\
 \text{separate, drop from }y &u&u+a-c&u+a-c&X\\
 \text{separate, drop from }x &u+d&u&u+d&Y
\end{array}
\]
For the bottom continuation the only possible drop fills its bottom
hole from a negative site. For the top continuation it brings its
particle to a nonnegative site. The distance from the one particle
to the one hole is \(b+c>a\). For two separate moves, both particles
are below \(a\), so a drop must fill a hole. It cannot fill the hole
of its own move and must therefore use the other one. Solving the
two cross-matching equations gives precisely the last two lines.
Conversely the indicated ranges make all these moves legal. The
exponents are obtained by summing \(b+2c+x+y+z+3\epsilon\).
The signs do not enter the individual squares. For instance the
bottom path has total exponent
\(b+2c+u+(u-c)+(u-f)+3\epsilon=a+3u+3\epsilon\).
The last two lines use the same intermediate state and drop exactly
when \(b=c\). They then add with equal signs by the two-move proof.
This gives the extra \(2XY\) in \eqref{Dpositive}.

For \(f=0\), the drop has to restore the empty state. Precisely the
bottom and top continuations allow this, each with
\(0\le x<c\). Their exponents are \(a+3x+3\epsilon\) and
\(a+2b+d+3x+3\epsilon\). Thus
\begin{equation}\label{Dzero}
              D=q^{2a}(1+X^2)P_c(q^6).
\end{equation}
For \(f>0\), subtracting \eqref{Dpositive} from \eqref{K} leaves
the factor
\begin{equation}\label{cross}
       (4-2\mathbf{1}_{b=c})XY-2(X+Y+X^2Y+XY^2)
\end{equation}
times \(q^{2a}P_f(q^6)\). For \(f=0\), since \(Y^2=q^{6c}\),
the result is
\begin{equation}\label{zeroresidual}
 K-D=q^{2a}\left(
    4XY-2(X+Y+X^2Y+XY^2)
          -2(1+X^2)\sum_{i=1}^{c-1} q^{6i}\right).
\end{equation}
Thus for \(f>0\) and odd \(d\) every even coefficient is nonnegative.
The additional negative even terms of \eqref{zeroresidual} will be
covered by upward moves, including when \(d=c\) is odd.

\subsection{Three explicit families of upward paths}
For even powers write \(t=q^2\), so that a squared monomial of
\(q\)-degree \(J\) contributes \(t^J\). For a function \(G\) of the
integer \(J\) write \(G^\vee(J)=G(L-J)\). Put
\(\operatorname{min}_{+}(x_1,\ldots,x_s)=\max(0,\min(x_1,\ldots,x_s))\). Define
\[
\begin{aligned}
 G_1(J)&=\operatorname{min}_{+}(2c,a,J-b-c,a+b+3c-J),\\
 G_2(J)&=\operatorname{min}_{+}(2c,b,J-b-c,2b+3c-J),\\
 G_3(J)&=\operatorname{min}_{+}(2b,c,J-2c,2b+3c-J).
\end{aligned}
\]
Then
\begin{equation}\label{triangles}
        [t^J]U\ \ge\ \sum_{i=1}^3\bigl(G_i(J)+G_i^\vee(J)\bigr).
\end{equation}
Here and below the notation \([t^J]U\) means \([q^{2J}]U\).
To see this, choose two of the three moves, in chronological order,
to use one color, with a bottom continuation. Let the third move
use the other color. For the pairs of lengths \((c,b),(c,a),(b,a)\)
respectively the exponents \(J\) of the paths are
\[
\begin{array}{c|c|c}
\text{pair} & J & \text{ranges}\\ \hline
(c,b)&b+c+1+2x+\epsilon+z&0\le x<c,\ 0\le z<a\\
(c,a)&b+c+1+2x+\epsilon+z&0\le x<c,\ 0\le z<b\\
(b,a)&2c+1+2x+\epsilon+z&0\le x<b,\ 0\le z<c .
\end{array}
\]
Here \(x\) is the upper endpoint of the first paired move, \(z\)
that of the lone move, and \(\epsilon\) the paired color. The values
of \(2x+\epsilon\) run once through a consecutive interval starting
at zero. Counting the pairs of summands gives the three displayed
minima, by intersecting the interval for one summand with the translate
of the reversed interval for the other. The top continuations add
respectively \(b+c,a+c,a+b\) to the three lines. Their counts are
\(G_i^\vee\), by the symmetry of each sum of two intervals.
These are disjoint families of paths with the time indices
distinguished. Even when the first two steps can be interchanged,
their contributions within an intermediate state add coherently,
so the square for that state dominates their separate squares.
This proves \eqref{triangles}.

\subsection{Covering the deficits}
First let \(d=2s>0\) and \(f>0\). The negative terms in
\eqref{cross} coming from \(X+Y\), including their prefactor, cost
at most \(8\) at any one \(t\)-degree, since the coefficients of
\(P_f\) are at most \(2\). Their support is contained in
\[
              b+c+3s\ \le J\le\ 2b+3c-3s .
\]
Indeed their starting degrees are \(2b+3s,b+c+3s\), and each runs
at most \(3f\) further. On this whole interval each of \(G_1,G_2,G_3\)
is at least \(3\), by \(c\ge2s+1\), \(b\ge c\) and \(s\ge1\). The
terms from \(X^2Y+XY^2\) are the reflections of these costs about
\(L/2\), since \(P_f(t^3)\) is symmetric of degree \(3f\). Use
\(G_i^\vee\) for them, even where the two ranges overlap. This
proves the desired nonnegativity.

Finally let \(f=0\), so \(d=c\) and \(a=b+c\).
In \eqref{zeroresidual} the costs from the first copy of the sum over
\(i\) are \(2\) at \(J=a+3i\), \(1\le i<c\). They are absent when
\(c=1\). If \(c\ge2\), each such \(J\) has \(G_1(J)\ge3\), since
\(J-a\ge3\) and \(a+b+3c-J\ge b+3\).
The other copy is its reflection. This already covers every negative
even term when \(c\) is odd, completing the assertion about the first
negative coefficient in that case.

When \(c=2s\) the terms \(X+Y\) in \eqref{zeroresidual} give extra
costs of \(2\) each at \(J=a+b+s\) and \(J=a+3s\).
At either position \(G_1\ge3\), \(G_2\ge2\), \(G_3\ge2\),
since \(J-b-c\ge3s\) and \(2b+3c-J\ge3s\).
These values cover the combined cost at most \(6\), including a
possible coincidence with a term of the sum. The reflected costs
are again covered by the reflected families, since
\(2a+2(b+s)+2(3s)=L\). This proves Theorem~\ref{small} and hence
Theorem~\ref{main}\textup{(A)}.\hfill\(\square\)

\begin{example}\label{tripleex}
For \((2,1,1)\) we have \(d=c=1\) and \(X=Y=q^3\).
Equation~\eqref{zeroresidual} gives
\(K-D=-4q^7+4q^{10}-4q^{13}\).
The first two moves of length one give the possible shapes in the
following table. We list the coefficients in \(S_2\) and the possible
last exponents, keeping repetitions from different moves.
\[
\begin{array}{c|r|l}
 (\rho_X,\rho_Y)&[\,(\rho_X,\rho_Y)\,]S_2&
 \text{exponents of the final move}\\ \hline
 ((2),\varnothing)& q^4& 2,2,3,3,6\\
 ((1,1),\varnothing)& q^2& 1,2,3,4,5\\
 ((1),(1))& -2q^2& 1,2,4,5\\
 (\varnothing,(2))& q^2& 1,2,3,4,5\\
 (\varnothing,(1,1))&1& 0,3,3,4,4
\end{array}
\]
Thus \(U=1+8q^6+8q^8+2q^{10}+8q^{12}+8q^{14}+q^{20}\).
Adding \(K-D\) shows how a negative coefficient can remain at
degree seven even though nonnegative paths cover both neighboring
even degrees.

For \((5,3,3)\), by contrast, \(d=2,\ f=1\) and \(X=Y=q^8\).
At \(J=9\) the two terms from \(X+Y\) in \eqref{cross} cost
four. Each \(G_i(9)\) equals three. The nine upward paths alone
therefore cover this cost.
\end{example}

\begin{example}
The triples \((4,3,2)\) and \((2,1,1)\) have different behavior
with respect to equal sums. The first has eight distinct subset
sums, whereas the second has \(2=1+1\). By Theorem~\ref{small},
each triple becomes positive under dilation by \(t\) exactly when
\(t\) is even. For odd \(t\) the first negative coefficients are
\(-2\) at \(13t\) and \(-4\) at \(7t\), respectively.
\end{example}

\section{Even dilations and distinct submultiset sums}\label{sumgap}
\subsection{The cost of increasing runs}\label{runs}

Call \(d_i\) the displacement at index \(i\) and give the index
the sign of \(d_i\). Cut each cycle just after every descent edge.
The resulting lists of indices are its \emph{increasing runs}.
By \eqref{slot} a run begins at a site \(h\ge0\), has strictly
negative interior sites, and ends with a step arriving at a site
\(k\ge0\). It consists of \(a\) negative displacements followed
by \(b\) positive ones, allowing either count to be zero.
A run of one sign must be a singleton, since a sequence of two
or more steps of that sign cannot satisfy the site conditions.
Each cycle has a mixed run, as an edge from a negative index to
a positive index is an ascent.

For the negative and positive displacements separately, let \(F_-\) and
\(F_+\) be the sums of \(\min(u,v)\) over all
unordered pairs of lengths \(u,v\) whose indices have the indicated
sign and belong to \emph{different} runs. Then
\begin{equation}\label{runcost}
 J=F_-+F_++\sum_{\text{runs}}(ah+bk)+\delta\sum_C|C|b_C .
\end{equation}
In an increasing run the negative steps have weakly increasing
lengths and the positive steps weakly decreasing lengths.
Summing the sites of negative indices forward from \(h\)
gives \(ah\) minus the sum of pairwise minima within that run.
Summing at positive indices backward from \(k\) gives \(bk\)
minus the corresponding sum of pairwise minima and the sum of
positive lengths in the run. This proves \eqref{runcost}, since
\(L_B\) is the total size plus twice the sum of all pairwise minima.

A set of indices is \emph{matched} if the absolute displacements
on its negative and positive indices have the same multiset of
values, say \(\mu_1\ge\cdots\ge\mu_m\). For a matched set \(E\)
that is a union of cycles, define its local length and cost by
\begin{equation}\label{localcost}
 L_E=\sum_{i=1}^m(2i-1)\mu_i,\qquad
 J_E=L_E+\sum_{i\in E}x_i+\delta\sum_{C\subseteq E}|C|b_C .
\end{equation}
The last sum runs over the cycles in \(E\). Restricting the proof
of \eqref{runcost} to \(E\) proves the same formula for \(J_E\)
with pairs and runs taken inside \(E\). Replacing cycles on \(E\)
changes the total cost by the change in \(J_E\), using the same
\(L_E\) before and after replacement.

\begin{lemma}\label{runbound}
Suppose \(E\) is a nonempty matched set as above and
\(c=\mu_m\). If there is just one run, its cycle is in increasing
order, its starting site \(u\) satisfies \(0\le u<c\), and
\(J_E=2m(u+\delta b_C)\). Every such \(u\) occurs. If there are
several runs, both signs split between runs and \(J_E\ge 2(m-1)c\).
\end{lemma}
\begin{proof}
With one run the first and last steps have length \(c\).
The sites first decrease and then increase, so every interior site
is negative exactly when \(0\le u<c\). Formula \eqref{runcost}
gives the cost.

Suppose there are several runs. If all negative indices lie in
one run, every cycle must meet this run, so there is just one
cycle. Its other runs are positive singletons. The mixed run then
starts at \(h\ge c\), having just received a positive singleton
step. But its first step is \(-c\) and must arrive below zero.
Similarly, if all positive indices lie in one run, its last step
is \(c\) from a negative site. It ends at \(k<c\), whereas the
following negative singleton requires \(k\ge c\). Thus both signs
split. For each sign, separating the \(l\) indices of that sign in
one nonempty group from the remaining \(m-l\) cuts at least
\(l(m-l)\ge m-1\) pairs. The two pair sums in \eqref{runcost}
therefore give the bound.
\end{proof}

\keepblock{10\baselineskip}
\begin{example}\label{runsample}
Take \(\lambda=(8,6,4)\), so \(L_B=46\). In type \(B\)
the cycle \((1\,2\,4\,6\,3\,5)\) with bit zero has starting
site \(0\) and successive sites \(0,-4,-10,-2,2,-6\).
Figure~\ref{fig:runs} shows the two increasing runs \((1,2,4,6)\) and \((3,5)\).
The negative parts split as \(\{4,6\}\) and \(\{8\}\), and the
positive parts as \(\{8,4\}\) and \(\{6\}\), giving \(F_-=F_+=10\).
The first run contributes \(2\cdot0+2\cdot2\), and the second
\(1\cdot2+1\cdot0\). Thus \(J=26\) by \eqref{runcost}, in agreement
with \(46-20=26\). There are two descents and the sign is negative.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.55cm,y=.245cm,font=\small,>=Stealth]
 \fill[accent!6] (-.3,0) rectangle (6.3,3.6);
 \draw[ink!55,dashed] (-.3,0)--(6.3,0);
 \node[left,ink] at (-.3,0){\(0\)};
 \node[left,ink] at (-.3,2.3){site};
 \foreach \i/\h in {0/0,1/-4,2/-10,3/-2,4/2,5/-6,6/0}
   \coordinate (p\i) at (\i,\h);
 \draw[ink,thick,->] (p0)--node[above right=-1pt]{\(-4\)} (p1);
 \draw[ink,thick,->] (p1)--node[above right=-1pt]{\(-6\)} (p2);
 \draw[ink,thick,->] (p2)--node[below right=-1pt]{\(8\)} (p3);
 \draw[ink,thick,->] (p3)--node[below right=-1pt]{\(4\)} (p4);
 \draw[accent,thick,->] (p4)--node[above right=-1pt]{\(-8\)} (p5);
 \draw[accent,thick,->] (p5)--node[below right=-1pt]{\(6\)} (p6);
 \foreach \i in {0,1,2,3,4,5,6} \fill[ink] (p\i)circle (2pt);
 \foreach \i in {0,4,6} \draw[clay,very thick] (p\i)circle (3.65pt);
 \foreach \i/\idx in {0/1,1/2,2/4,3/6,4/3,5/5,6/1}
    \node[below] at (\i,-10.6) {\(\idx\)};
 \node[below left] at (-.3,-10.6){index};
\end{tikzpicture}
\caption{The two runs of Example~\ref{runsample}. The labels on
the segments are displacements. Each circled nonnegative arrival
is a cut. The last site repeats the first.}
\label{fig:runs}
\end{figure}

\subsection{The first coefficients}

\begin{lemma}\label{initialinterval}
Suppose \(r\ge2\), put \(c=\lambda_r\) and \(J_0=2(r-1)c\).
In degrees \(0\le j<J_0\) the only nonzero coefficients are at
multiples of \(2r\). The constant is one, and each other such
coefficient is two in type \(B\) and one in type \(D\).
The same statement includes \(j=J_0\) in type \(B\).
\end{lemma}
\begin{proof}

Apply Lemma~\ref{runbound} to the full set of indices.
Several runs cost at least \(J_0\).

With a single run the indices are in increasing order and its initial
integer \(u\) ranges from \(0\) to \(c-1\). Its cost is
\(2r(u+\delta b_C)\), giving the stated coefficients.
At equality \(J=J_0\), any other object has precisely two groups
of each sign, since splitting into three nonempty groups cuts
strictly more pairs than merging two of them. A singleton run of
just one sign would have strictly positive \(ah+bk\), so there
are exactly two mixed runs. Their initial and terminal sites are
all zero. In type \(B\) all bits are zero and exchanging the two
terminal edges is a sign-reversing involution.
\end{proof}

\paragraph{The endpoint in type \(D\).}
With the notation of Lemma~\ref{initialinterval}, let \(u\) be
the multiplicity of \(c\). For even \(r\) the exact value is
\[
 [q^{2(r-1)c}]N^0_\lambda(q)
  =\mathbf 1_{r\mid c}+
  \begin{cases}
    1+\mathbf 1_{u=2},& r=2,\\
    u^2+\mathbf 1_{u=r-1}
       \bigl(1+\mathbf 1_{\lambda_1=(r-1)c}\bigr),&r\ge4.
  \end{cases}
\]
Indeed, a single run contributes \(\mathbf 1_{r\mid c}\).
For two runs the lemma forces both ends of each run to be at
zero. Thus the two sets of parts in each run have equal sum.
Conversely, if each sign has \(r-1\) separated pairs
and every such pair has minimum \(c\), the grouping gives unique increasing runs, since taking all the negative
steps first makes every interior site strictly negative.
There are two ways to attach their terminal edges. Closing the
runs separately gives four bit choices of positive sign, whereas
joining them gives two of negative sign. All run lengths are
even by the count below. After division by two this gives one
per unordered pair of runs. In type \(B\), for arbitrary \(r\),
two runs at this cost require all bits to be zero, so the two
attachments cancel even if both runs have odd length.

For \(r=2\) the runs simply match the two labelled parts of
each sign by length. For \(r\ge4\), cutting exactly \(r-1\)
pairs of each sign forces group sizes \(1,r-1\) on each side.
Every cut pair must have minimum \(c\), so the singleton has
length \(c\) or is the unique larger part when \(u=r-1\).
Putting the two singletons together gives
\(u^2+\mathbf 1_{u=r-1}\) choices, with run lengths \(2,2(r-1)\).
Putting them in different runs requires their lengths to sum
to \(\sum_i\lambda_i\). This happens only when both are the
unique larger part on their respective sides and that part is
\((r-1)c\). It gives one more choice, with both runs of length
\(r\). This proves the formula.

\begin{example}
For \((3,1,1,1)\) in type \(D\), \(r=4,\ c=1,\ u=3\).
The endpoint \(2(r-1)c=6\) has coefficient \(9+1+1=11\).
The last summand uses the equality \(3=1+1+1\). This explains
the first nonconstant entry for this type in Example~\ref{twotypes}.
\end{example}

\subsection{Cancellation and reflection}\label{cancel}

To prove the dilation assertion set
\begin{equation}\label{constants}
 Q=2^{r+1}(2r)!,\qquad M=Q+6r+10,\qquad H=10r^2M .
\end{equation}
\begin{theorem}\label{gapfamily}
If the parts all have the same parity and \(g(\lambda)\ge4H\),
then \(\lambda\) is positive. In particular, the first assertion of
Theorem~\ref{main}\textup{(B)} holds with \(T_r=4H\).
\end{theorem}
In the next two lemmas we assume only \(g=g(\lambda)\ge4H\).
Every part is at least \(g\), by comparison with the empty
submultiset. Since demands sum to zero around each cycle, the
condition \(g>0\) forces each cycle to be matched. A cycle \(C\)
with \(m\) pairs has sign \((-1)^{e(C)-1}\). When all parts have
the same parity, each local cost \(J_C\) is even. For even parts all
sites on \(C\) have the same parity and \(L_C\) is even. For odd parts
the sites alternate in parity, so their sum and \(L_C\) both have
parity \(m\bmod 2\). The bit term is always even.

An edge \(i\to\pi(i)\) arrives at \(x_{\pi(i)}\). Call an object
\emph{admissible} if within each color the arrivals on edges from
positive to negative indices are distinct, and likewise on edges
from negative to positive indices. We can restrict the sum in
\eqref{signedexcess} to admissible objects. For a violation, take
the lexicographically first pair of target indices with equal
arrivals, the same color and the same direction of sign change.
For these targets \(a,b\) replace \(\pi\) by
\(\pi'=(a\,b)\pi\), keeping sites and colors at all indices.
Equality of arrivals preserves the displacement
equations. The two edges keep their descent status because their
sources have one sign and their targets the opposite sign.
Each target retains its predecessor's sign and color. Thus the
set of violating pairs is unchanged, and the operation is a
fixed-point-free involution. It splits or joins cycles, changing their number
by one. The resulting cycles are still matched, the cost is
unchanged, and the sign is reversed.

\begin{lemma}\label{costrange}
For a cycle \(C\) in an admissible object with
\(2\le e(C)\le2m-2\) and
matched lengths \(\mu_1\ge\cdots\ge\mu_m\), we have \(m\ge2\) and
\begin{equation}\label{replacementwindow}
 2(m-1)\mu_m+2g\le J_C\le
 2L_C-2m(1-\delta)-2(m-1)\mu_m-2g .
\end{equation}
\end{lemma}
\begin{proof}
The bounds on \(e(C)\) give \(m\ge2\). Both signs split by Lemma~\ref{runbound}.
Thus the pair contributions in \eqref{runcost} give at least
\(2(m-1)\mu_m\). If every run had displacement zero, all runs
would be mixed and would have the same starting site. Their
initial indices would then be arrivals from positive to negative
indices of the same color at the same site, contradicting
admissibility. The run displacements sum to zero, so at least
two are nonzero. Each such displacement \(k-h\) is a difference
of submultiset sums with \(|k-h|\ge g\). In a mixed run \(ah+bk\ge |k-h|\).
In a negative singleton
\(h\ge h-k\), and in a positive singleton \(k\ge k-h\). This
proves the lower bound.

Let \(R(i)=2r+1-i\). Reflect the entire object by taking
\(\pi'=R\pi R\), \(x'_{R(i)}=-1-x_i\) and complementing each
bit. Since \(d_{R(i)}=-d_i\), displacements change sign. The site condition \eqref{slot} is
preserved because ascents and descents interchange. The two
conditions of admissibility also interchange. The reflected cycle
has \(2m-e(C)\) descents, so reflection preserves each cycle sign.
For any matched union of cycles \(E\), \eqref{localcost} gives
\[
       J'_{R(E)}=2L_E-|E|(1-\delta)-J_E .
\]
Apply the lower bound to the image of \(C\) to get the upper bound.
\end{proof}

\subsection{Replacing a cycle without changing the cost}\label{replacement}

\begin{lemma}\label{replacelemma}
For a cycle as in Lemma~\ref{costrange} fix any even integer
\(J^*\) with \(|J^*-J_C|\le1\). There are at least \(Q\) ways to
replace \(C\) on its indices by positive cycles of combined local
cost \(J^*\), preserving admissibility and leaving all other cycles fixed.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{costrange}. Reflection acts on the
local cost of \emph{any} collection of cycles on this set of indices
by the same formula with \(L_C\) fixed. If \(J^*\) exceeds the
midpoint, reflect the whole object and the target \(J^*\), make the replacement and
reflect back. This restores the other cycles and preserves both
distinctness conditions. Thus we may write
\[
 J^*=2p\le L_C-m(1-\delta),\qquad
 B_k=\sum_{i=k+1}^m(i-1)\mu_i,\quad 1\le k\le m-1 .
\]
Choose the smallest \(k\) for which \(y=p-B_k\ge H\). Such a
\(k\) exists since \(p-B_{m-1}\ge g-1\ge H\) by
\eqref{replacementwindow}. If \(k\ge2\), minimality gives
\(y<(k-1)\mu_k+H\). If \(k=1\), then \(y\le W/2\), where
\(W=\sum_i\mu_i\), since \(L_C=W+2B_1\).

Match the equal lengths on the two sides in a fixed way.
Use one increasing cyclic list on the first \(k\) matched pairs and
a separate two-cycle on each remaining pair, all with bit zero.
Write \(u\) and \(z_i\), \(i>k\), for their respective starting
sites. The target cost and the site ranges are exactly
\begin{equation}\label{replacementbox}
 ku+\sum_{i>k}z_i=y,\qquad
 0\le u<\mu_k,\qquad 0\le z_i<\mu_i .
\end{equation}
Indeed the difference between \(L_C\) and the sum of the new
individual length expressions is \(2B_k\). For an increasing
cyclic list with starting site \(z\) and total positive
displacement \(V\), the two arrivals in the admissibility conditions
are \(z\) and \(z-V\).
By Lemma~\ref{runbound} all the new cycles have positive sign and
all listed starting sites satisfy \eqref{slot}.

If \(k\ge2\), restrict each \(z_i\) to \([0,kM-1]\). If \(k=1\),
restrict each \(z_i\) to the \(M\) consecutive integers beginning
at \(\lfloor y\mu_i/W\rfloor\). In the first case \(kM<\mu_i\),
and in the second \(y\mu_i/W\le\mu_i/2\) and \(M<\mu_i/2\), so
these intervals lie in the required ranges.
For \(k\ge2\) the sum of the chosen sites is at most \(r^2M<H\)
and \(y<(k-1)\mu_k+H<k\mu_k\).
For \(k=1\) the determined value of \(u\) differs from
\(y\mu_1/W\) by at most \(rM\), while
\(H/r\le y\mu_1/W\le\mu_1/2\).
Hence any integral \(u\) so obtained lies in its required range.

Reserve the site \(z_{k+1}\) until last. Choose the other sites
successively, avoiding collisions with previously chosen and
external arrivals. At most \(2r\) values are forbidden at each step,
since each existing edge forbids at most one value. For the last
site \(z=z_{k+1}\), exactly \(M\) choices make \(u\) integral,
since it must satisfy \(z\equiv y-\sum_{i>k+1}z_i\pmod k\)
in an interval of \(kM\) consecutive integers. This also holds
when \(k=m-1\). As \(z\) increases, \(u\) strictly
decreases. At most \(4r\) choices conflict with existing arrivals
for either of these two cycles. A collision between the two new
cycles requires
\[
   u=z\qquad\text{or}\qquad
   u-\sum_{i=1}^k\mu_i=z-\mu_{k+1}.
\]
Each equality rules out at most one choice. Thus at least
\(M-4r-2=Q+2r+8>Q\) choices remain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gapfamily}]
Now assume all parts have the same parity. Every negative cycle has
an even number of descents between \(1\) and \(2m-1\), hence satisfies
Lemma~\ref{costrange}. Its local cost is even, so take \(J^*=J_C\).
At a fixed cost,
join each admissible negative object to the
objects obtained by replacing its negative cycle with least
minimum index as in Lemma~\ref{replacelemma}. The neighbors have
positive sign and each negative object has at least \(Q\) neighbors.
Conversely a positive object has at most \(Q\) possible predecessors.
There are at most \(2^r\) subsets of its cycles, at most \((2r)!\)
cyclic orders on a chosen union, and two choices for the original
bit. The chosen subset specifies the labeled indices even for
repeated lengths. Starting at the least index, increasing the
initial site by one increases the cost by the cycle length. Hence the cost
determines that integer uniquely if it exists. Counting incident
pairs proves the nonnegative excess at each cost. The cancellation
in Section~\ref{cancel} and \eqref{signedexcess} give positivity.

For the original partition with \(g(\lambda)>0\), the gap is a
positive integer and \(g(t\lambda)=t g(\lambda)\ge t\). Every even
\(t\ge4H\) therefore gives even parts and the required gap. All
constants in \eqref{constants} depend only on \(r\).
\end{proof}

\keepblock{10\baselineskip}
\begin{example}
The replacement equation can have solutions even at small scales.
For the negative cycle in Example~\ref{runsample} the two sets of
arrivals tested for admissibility are \(\{0,2\}\) and
\(\{-10,-6\}\). Take \(m=3,\ p=13,\ k=2\) in
\eqref{replacementbox}. Here \(B_2=8\) and
\(2u+z_3=5\) has two solutions \((u,z_3)=(1,3),(2,1)\).
Both give positive objects with cycles \((2\,3\,4\,5)\) and
\((1\,6)\), each with bit zero. Their two sets of arrivals are
\(\{u,z_3\}\) and \(\{u-14,z_3-4\}\), with no repetitions.
Here the gap is only \(2\). These two replacements illustrate
the equation without requiring the uniform bound.
\end{example}

\keepblock{21\baselineskip}
\begin{example}\label{dilex}
Take \(r=4\), put \(T=4H\), and let \(\lambda=T(3,2,2,2)\).
Its submultiset sums are \(T(2i+3j)\) with \(0\le i\le3\) and
\(j=0,1\). After division by \(T\), parity distinguishes the two values of \(j\), and
\(3T,4T\) differ by \(T\), so \(g=T\). The following two cycles,
both of bit zero, form an admissible negative object.
\[
\begin{array}{c|c|c|c}
 C&\text{sites in cyclic order}&e(C)&J_C\\ \hline
 (2\,3\,5\,7\,4\,6)&T(0,-2,-4,-1,1,-2)&2&11T\\
 (1\,8)&(2,2-2T)&1&4
\end{array}
\]
For the first cycle \(L_C=19T\), \(p=11T/2\), \(B_1=6T\)
and \(B_2=4T\). Thus \(k=2\) and \eqref{replacementbox} becomes
\(2u+z_3=6H\). Replace the cycle by \((3\,4\,5\,6)\) and
\((2\,7)\), both of bit zero, with \(u=3H-j,\ z_3=2j\) for
\(0\le j<M\). Including the unchanged cycle, the two sets of
arrivals are
\[
       \{u,z_3,2\},\qquad \{u-5T,z_3-2T,2-2T\}.
\]
Since \(H=160M\), a repetition occurs only at \(j=1\), when
\(z_3=2\) and both sets have a repeated arrival. This leaves
\(M-1>Q\) replacements for either value of \(\delta\).
\end{example}

\begin{proposition}\label{mixedparity}
In \eqref{constants} replace \(Q\) by \(8\cdot3^r(2r)!\)
and adjust \(M,H\) accordingly. If \(g\ge4H\), every even-degree
coefficient is nonnegative, with no parity restriction on the parts.
\end{proposition}
\begin{proof}

The proof of \eqref{replacementwindow} uses no parity assumption
on the parts, but the condition \(2\le e(C)\le 2m-2\) matters.
A one-run cycle has even local cost \(2m(u+\delta b_C)\).
When \(e(C)=2m-1\) its reflection has one run, so the original
cost is again even by the reflection formula. Consequently every
odd-cost cycle, as well as every negative cycle, satisfies the
two-sided run condition. Also \(J-\sum_C J_C\) is
twice a sum of pairwise minima, hence even. Given an admissible
negative object of even total cost, choose a negative cycle with
even local cost if one exists and replace it as before. Otherwise
all its negative cycles have odd local cost, and their number is
odd. There must then be a positive cycle of odd local cost.
Choose one cycle of each kind in a fixed order. Replace both by
collections of positive cycles, raising the local cost on the negative
cycle by one and lowering it on the positive cycle by one. The two
desired costs are even and still at least
\(g-1\ge2H\) inside the two bounds without their \(g\) terms.
Thus the construction using \eqref{replacementbox} applies to
each adjusted cost, choosing the orientation separately for each
replacement. The second replacement respects all arrivals already
fixed by the first. Keep at least \(Q\) choices for the first and
one compatible choice for the second in each case. The two supports
are disjoint, so the results are distinct. All have positive sign
and the same total cost.

For the reverse count, indicate whether one or two cycles were
replaced, distribute the resulting cycles into the unchanged set
and up to two ordered sets to undo, the first corresponding to the
negative cycle. Choose the two original cyclic
orders and their bits. This gives at most \(2\cdot3^r(2r)!\cdot4\)
possibilities, since the product of the factorials of the two
disjoint index-set sizes is at most \((2r)!\). The individual
starting sites are forced by the local costs and the prescribed
adjustments. The same incidence argument proves the assertion.

\end{proof}

\section{A negative coefficient from an equal sum}\label{equal}

\begin{theorem}\label{resonance}
Fix an odd integer \(k\ge13\). The partition \(\lambda=(kt,t^k)\), with
\(k\) copies of \(t\), fails positivity in types \(B\) and \(D\) for
all sufficiently large integers \(t\). The same conclusion holds
for \(k=11\) and all sufficiently large odd \(t\).
\end{theorem}

\subsection{Contributions from two cycles}

Fix an odd integer \(k\ge9\) and a positive integer \(t\).
For \(\lambda=(kt,t^k)\) we have \(r=k+1\), \(L_B=(k^2+3k)t\)
and \(g(\lambda)=0\). The only way two different submultisets can
have equal sums is to match the long part \(kt\) against all \(k\)
short parts \(t\). Thus a cycle object with two cycles either has
two matched cycles or has one long displacement in each cycle
opposed by all short displacements of the other sign. Call the
latter pair \emph{complementary}. We use all cycle objects of
Section~\ref{cyclecount}. Put
\[
 F=\kappa_\delta N^\delta_\lambda,\qquad
 U_s(z)=(1+z^\delta)\sum_{a=0}^{s-1}z^a\quad(s\ge1).
\]
For a matched cycle with \(m\) pairs of minimum length \(s\) and
one run, \(U_s(q^{2m})\) records its local costs by
Lemma~\ref{runbound}.

\begin{lemma}\label{multicycle}
Suppose \(j\) satisfies at least one of
\begin{equation}\label{ranges}
  \mathrm{I}.\quad j<(4k-4)t,\qquad
  \mathrm{II}.\quad j<(4k-2)t,\quad j\equiv2\pmod4 .
\end{equation}
The contribution of objects with at least two cycles to
\([q^j]F\) is the coefficient of \(q^j\) in
\begin{equation}\label{resonantexpression}
 q^{2kt}\left[
  \bigl(k^2U_t(q^2)+U_{kt}(q^2)\bigr)U_t(q^{2k})+
  U_t(q^r)^2(1-q^{rt})^{2k-2}\right].
\end{equation}
The first term counts matched cycles and the second complementary
cycles, with their signs.
\end{lemma}
\begin{proof}
Each cycle contains both signs. With three or more cycles, each
sign splits into at least three groups and cuts at least \(2k-1\)
pairs of minimum \(t\). For group sizes \(n_i\) this number is
\[
  \binom{k+1}{2}-\sum_i\binom{n_i}{2}
  \ \ge\ \binom{k+1}{2}-\binom{k-1}{2}=2k-1 .
\]
Indeed merging groups reduces the count, and for three groups
moving any excess above size one into a largest group minimizes
it at sizes \(1,1,k-1\).
Formula \eqref{runcost} then gives \(J\ge(4k-2)t\).

For two matched cycles let \(l\le(k+1)/2\) be the number of pairs in
the smaller cycle. Separating the cycles costs
\(2l(k+1-l)t\), and the remaining cost is the sum of their
individual costs from \eqref{runcost}. For \(l\ge3\) the separation
alone costs at least \(6(k-2)t>(4k-2)t\). For \(l=2\) it costs
\(4(k-1)t\). Any extra run then adds at least \(2t\) by the
run estimate of Lemma~\ref{runbound} applied within its
cycle. If both cycles have one run, their individual costs are
multiples of \(4\) and \(2(k-1)\), respectively. Since \(k\)
is odd, both costs and the separation cost are divisible by \(4\).
This rules out the second range, and the separation cost alone
rules out the first.

For \(l=1\) the separation costs \(2kt\). An extra run in the
larger cycle adds at least \(2(k-1)t\), reaching \((4k-2)t\).
The isolated pair matches two short parts in \(k^2\) ways or
the two long parts in one way. The larger cycle has minimum
length \(t\) in either case. An increasing cycle of \(m\) pairs
with minimum length \(s\) contributes \(U_s(q^{2m})\) for its
individual cost. This gives the first product in
\eqref{resonantexpression}.

For a complementary pair first consider the cycle with one
negative long displacement and \(k\) positive short ones.
Start with the long displacement.
The positive indices increase up to their maximum and then
decrease, since the sites increase strictly as the short steps
are taken. If \(h\) short indices follow the maximum,
\(0\le h\le k-1\), there are
\(\binom{k-1}{h}\) choices and the initial site is precisely
\(ht+w\), \(0\le w<t\). Indeed the site at the maximum is
\(w-t\) and its outgoing edge reaches \(w\). The cycle has
sign \((-1)^h\) and the sum of its source sites is
\[
 (k+1)(ht+w)-k(k+1)t/2 .
\]
For the other cycle, start just after its positive long step.
The negative indices decrease up to their minimum and then
increase. Choosing \(h\) short indices before the minimum gives
the same range, sum and sign, since the minimum starts at \(w\)
and ends at \(w-t\). In both cases the \(r\) sites, as a set,
are \(ht+w-it\) for \(0\le i\le k\). In each cycle the \(h\)
decreasing edges between short indices and the unique edge from
a positive to a negative index give \(h+1\) descents, hence
sign \((-1)^h\) independently of the bit since \(r\) is even.
Each selected subset fixes both ordered strings. Conversely these
sites enforce exactly the resulting ascents and descents, including
when \(w=0\). The choices are independent on the two cycles.
In each cycle the sum over \(h\) gives
\(\sum_h(-1)^h\binom{k-1}{h}q^{rht}=(1-q^{rt})^{k-1}\), and
summing over \(w\) and the bit gives \(U_t(q^r)\). Finally
\(L_B-krt=2kt\), proving the second term.
\end{proof}

\keepblock{9\baselineskip}
\begin{example}\label{examplecomp}
For \((26,2^{13})\), consider the two cycles
\[
 (14\,17\,18\,\cdots\,28\,16),\qquad (1\,2\,\cdots\,13\,15)
\]
with both bits zero. The first has \(h=1,w=1\), and the second
has \(h=w=0\). Their sites start at \(3\) and \(0\), and the
site sums are \(-140\) and \(-182\). The two cycles have two
descents and one descent, respectively. They give a negative
object at cost \(416-140-182=94\). Figure~\ref{fig:opposite}
locates the three descents.
\end{example}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.425cm,y=.093cm,>=Stealth,font=\scriptsize]
\foreach \shift/\lab in {0/{\text{two descents}},18/{\text{one descent}}}{
 \begin{scope}[shift={(\shift,0)}]
   \fill[accent!7] (-.5,0) rectangle (14.5,5.7);
   \draw[dashed,ink!60] (-.5,0)--(14.5,0);
   \node[left,ink] at (-.54,0) {\(0\)};
   \node[above,font=\small] at (7,6.3) {\(\lab\)};
   \node[left] at (-.5,-29.9) {\(i\)};
   \draw[ink!25] (-.5,-27.6)--(14.5,-27.6);
 \end{scope}
}
\foreach \p/\id/\x in {0/14/3,1/17/-23,2/18/-21,3/19/-19,4/20/-17,5/21/-15,6/22/-13,7/23/-11,8/24/-9,9/25/-7,10/26/-5,11/27/-3,12/28/-1,13/16/1,14/14/3}{
  \coordinate (a\p) at (\p,\x);
  \node at (\p,-30.4) {\(\id\)};
}
\draw[ink,thick] (a0)--(a1)--(a12);
\draw[clay,very thick] (a12)--(a13)--(a14);
\foreach \p in {0,...,14} \fill[ink] (a\p) circle (1.7pt);
\foreach \p in {13,14} \draw[clay,thick] (a\p) circle (3.1pt);
\node[right] at (a0){\(3\)};
\node[below right] at (a1){\(-23\)};
\node[above left=1pt] at (a12){\(-1\)};
\node[below right=2pt] at (a13){\(1\)};
\node[above right] at (a14){\(3\)};
\begin{scope}[shift={(18,0)}]
\foreach \p/\id/\x in {0/1/0,1/2/-2,2/3/-4,3/4/-6,4/5/-8,5/6/-10,6/7/-12,7/8/-14,8/9/-16,9/10/-18,10/11/-20,11/12/-22,12/13/-24,13/15/-26,14/1/0}{
  \coordinate (b\p) at (\p,\x);
  \node at (\p,-30.4) {\(\id\)};
}
\draw[ink,thick] (b0)--(b13);
\draw[clay,very thick] (b13)--(b14);
\foreach \p in {0,...,14} \fill[ink] (b\p) circle (1.7pt);
\draw[clay,thick] (b14) circle (3.1pt);
\node[above] at (b0){\(0\)};
\node[above] at (b14){\(0\)};
\node[right=2pt] at (b13){\(-26\)};
\end{scope}
\end{tikzpicture}
\caption{Sites along the complementary cycles of Example~\ref{examplecomp}.
Read the indices from left to right, repeating the first at the end.
The circled arrivals mark the descents \(28\to16\), \(16\to14\)
and \(15\to1\).}
\label{fig:opposite}
\end{figure}

\subsection{Choosing a degree}\label{choosej}

Take an integer \(v\) with \(1\le v<t\) and set
\begin{equation}\label{target}
           j=2kt+r(t+v).
\end{equation}
Suppose \(j\) satisfies \eqref{ranges}. To bound the contribution
of the matched cycles, write \(a,b\) for the exponents chosen in
\(U_s(z),U_t(z)\), respectively, where \(s=t\) or \(kt\). Then
\[
 a+kb=r(t+v)/2,\qquad
 0\le a\le s-1+\delta,\quad 0\le b\le t-1+\delta .
\]
Each pair of exponents has weight at most four. When \(s=t\),
the allowed values of \(b\) lie in an interval of length \(t/k\).
When \(s=kt\), there are at most \(t+1\) choices. Thus the first
term in \eqref{resonantexpression}, including the outer shift,
contributes at most
\begin{equation}\label{matchedestimate}
                 4k^2(t/k+1)+4(t+1).
\end{equation}
For the complementary cycles the contribution is exactly
\begin{equation}\label{opposedestimate}
 [z^{t+v}]\frac{(1+z^\delta)^2(1-z^t)^{2k}}{(1-z)^2}
     =4\bigl(t-(2k-1)(v+1-\delta)\bigr).
\end{equation}
Indeed \(t+v<2t\), so only \(1-2kz^t\) is needed from the
binomial expansion. For \(a\ge1\) the coefficient of \(z^a\) in
\((1+z^\delta)^2/(1-z)^2\) is \(4(a+1-\delta)\).

\begin{proof}[Proof of Theorem~\ref{resonance}]
Choose \(v\) to be the greatest odd integer strictly below \(5t/8\).
Then \(5t/8-2\le v<5t/8\), so \(1\le v<t\) for all sufficiently
large \(t\). The degree in \eqref{target} satisfies
\[
       j-(4k-4)t<\tfrac{3}{8}(15-k)t.
\]
For \(k\ge15\) this gives range \(\mathrm{I}\). For \(k=13\)
we have \(j=40t+14v\equiv2\pmod4\) and \(j<(4k-2)t\), giving
range \(\mathrm{II}\). For \(k=11\) and odd \(t\),
\(j=34t+12v\equiv2\pmod4\) and \(j<83t/2<42t\), also in
range \(\mathrm{II}\).

It remains to bound the contribution of objects consisting of
one cycle. Fix a cyclic order and its bit. Increasing the starting
site by one increases \(J\) by \(2r\), so there is at most one
object at the specified cost. There are \((2r-1)!\) orders and
two bits. Combining this bound with \eqref{matchedestimate} and
\eqref{opposedestimate} yields
\[
 \begin{aligned}
 {}[q^j]F
 &\le 4k^2(t/k+1)+4(t+1)+4\bigl(t-(2k-1)v\bigr)+2(2k+1)!\\
 &\le -\frac{2k-21}{2}\,t+4(k^2+4k-1)+2(2k+1)! .
 \end{aligned}
\]
The slope is negative for \(k\ge11\). This proves the theorem
for the indicated values of \(t\), and completes Theorem~\ref{main}\textup{(B)}.
\end{proof}

\keepblock{24\baselineskip}
\begin{example}\label{twonegatives}
The contributions in \eqref{resonantexpression} can already force
a negative coefficient at small values of \(t\). The matched and
complementary columns give the contributions to \(F\). The last
column gives the coefficient after division by \(\kappa_\delta\).
\begin{center}
\begin{tabular}{cccrrr}
\toprule
\(\lambda\)&\(j\)&type&matched&complementary&
\([q^j]N^\delta_\lambda\)\\
\midrule
\((18,2^9)\)&66&\(B,C\)&6&\(-60\)&\(-54\)\\
 &66&\(D\)&8&\(-128\)&\(-60\)\\
\((26,2^{13})\)&94&\(B,C\)&6&\(-92\)&\(-86\)\\
 &94&\(D\)&8&\(-192\)&\(-92\)\\
\((240,16^{15})\)&880&\(B,C\)&954&\(-980\)&\(-26\)\\
 &880&\(D\)&956&\(-1096\)&\(-70\)\\
\bottomrule
\end{tabular}
\end{center}
We use \(v=1,1,9\), respectively, in \eqref{target}. In each example
the one-cycle contribution vanishes. The offsets of the \(2r\)
sites from the starting site, divided by \(t\), alternate in parity,
so \(r\) are odd. Since \(r\) is even and \(t\) divides \(r\)
in these examples, the site sum is divisible by \(2t\). The same
holds for \(L_B\) and the bit correction, whereas
\(66\equiv94\equiv2\pmod4\) and \(880\equiv16\pmod{32}\).

At degree \(66\) the equation \(a+9b=15\) has no solution for a
short isolated pair. For the long pair the solutions are
\((15,0),(6,1)\), of weights \(2,4\) in type \(B\) and \(4,4\)
in type \(D\). At degree \(94\) the equation \(a+13b=21\) has no solution for
a short isolated pair. For the long pair it has
\((a,b)=(21,0),(8,1)\), of weights \(2,4\) in type \(B\) and
\(4,4\) in type \(D\). At degree \(880\) a short pair gives
only \((5,13)\) in \(a+15b=200\), contributing \(4\cdot15^2\).
For a long pair \(b=0,\ldots,13\) contribute, giving \(54\) in
type \(B\) and \(56\) in type \(D\). Formula
\eqref{opposedestimate} gives the complementary column.
\end{example}

\section{The largest part and its multiplicity}\label{blocksection}

We give structural consequences for ordinary positivity. The
largest part may vary without bound. We first allow it to occur
once and then any number of times. For a fixed partition \(\mu\)
of \(m\), the notation \((d^k,\mu)\) means adjoining \(k\)
copies of \(d\). A positive length means that the resulting
conjugacy class is positive.

\subsection{Varying the largest part}\label{giant}

Fix any nonempty tail \(\mu\) of size \(m\), with an odd number
of parts in type \(D\). Write
\[
 B=L_\delta(\mu)+2m+\delta,\qquad F_d=N^\delta_{(d,\mu)}
 \quad(d>m).
\]
Here \(L_\delta(\mu)\) is the same linear form, also when \(\mu\)
alone does not index a class. Thus \(F_d\) is symmetric about
\(B+d-1\).

For the type \(D\) tail \((1)\), only \(d\ge3\) indexes a
class in our rank convention. Here \(F_d=(1+q^4)I_d(q^2)\)
by \eqref{Dtwo}, so all admissible lengths are positive.
For this tail alone, include the formal positive length \(d=2\)
from the same polynomial in the following theorem and omit it
when listing actual classes.

\begin{theorem}\label{gianttest}
Either no \(d>m\) is positive, or every \(d\ge B\) is positive.
In the latter case the positive \(d>m\), together with zero,
form a numerical semigroup (an additive submonoid of the nonnegative integers
with finite complement). One finite list gives all its gaps.
Set \(a_j=0\) for \(j<0\) and compute
\[
 a_j=[q^j]F_{m+1}+a_{j-2m-2}\qquad(0\le j<2B).
\]
If some \(a_j<0\), no \(d>m\) works. Otherwise the failures
among \(d>m\) are exactly the half differences
\[
 (j-i)/2>m,\qquad 0\le i<j<2B,\quad i\equiv j\pmod2,
 \quad a_i>a_j .
\]
\end{theorem}

\begin{proof}
Use the configurations of \eqref{up}. Write \(f_C(q)\) for the
coefficient at \(C\) after processing the tail, and \(H_Z(C)\)
for the empty sites on board \(Z\). For \(d>m\), no downward
move of length \(d\) is possible, by energy. Thus
\(H_Z(C)+d\subset H_Z(C)\), and the possible targets of upward
moves are exactly \(H_Z(C)\setminus(H_Z(C)+d)\).
The resulting state determines the source and the move. Indeed
before the move each residue class modulo \(d\) on each board is
occupied up to a last site. After the move there is just one
place to move back down. Therefore the squares in the recursion
give the formal series identity
\[
 F_d=(1-q^{2d})\sum_{j\ge0}a_jq^j,\qquad
 \sum_{j\ge0}a_jq^j=
 \frac1{\kappa_\delta}\sum_C f_C(q)^2
 \sum_Z\sum_{x\in H_Z(C)}q^{2(m+x+\epsilon_Z)} .
\]
All exponents on the right are nonnegative since no empty site
lies below \(-m\). Taking \(d=m+1\) gives the recursion in the
statement. Positivity at any \(d>m\) forces every \(a_j\ge0\)
by expansion of \(1/(1-q^{2d})\).

On each board all sites from \(m\) onwards are empty. Hence
\((1-q^2)\sum_j a_jq^j\) is a polynomial. It is symmetric about
\(B\), of degree \(2B\), by dividing \(F_{m+1}\) by
\(1+q^2+\cdots+q^{2m}\). Thus \(a_j=a_{j-2}\) for \(j>2B\)
and symmetry gives \(a_j+a_{2B-2-j}=a_{2B-(j\bmod 2)}\)
for \(0\le j\le2B\).
The last index before stabilization satisfies
\(a_{2B}=a_{2B-2}+1\), since \(F_{m+1}\) is monic
by \cite[\S2(d)--(e)]{positive} and the denominator is monic.
For the formal type \(D\) exception use \eqref{Dtwo} directly.
If the displayed finite list is nonnegative
then so are all \(a_j\), and each parity reaches its maximum
at its eventual constant value. Consequently a negative
coefficient \(a_j-a_{j-2d}\) occurs exactly at one of the pairs
in the statement. Finally \(F_{d+e}=F_d+q^{2d}F_e\) gives
closure under addition. In the nonempty case the integers
\(1,\ldots,m\) and the indicated half differences are precisely
the gaps.
\end{proof}

Even in type \(B\) the positive lengths need not form an interval.
Here are three examples. The last column always concerns \(d>m\).
\[
\begin{array}{c|r|r|r|l}
 \mu&m&B&\min_j[q^j]N_\mu&\text{positive lengths}\\ \hline
 (5,3,1,1,1)&11&58&0&\text{all except }13\\
 (3,3,1,1,1)&9&52&0&\text{none}\\
 (3,1^5)&8&55&-278&\text{all}
\end{array}
\]

Here are details of the finite comparisons. For all three tails every
part is odd, so \(f_C(q)^2\) has only even powers, for the following reason.
Every allowed move of odd length \(b\) ending at \(y\)
increases the sum of \(\binom{x+1}{2}\) over occupied sites relative
to the vacuum by \(by-\binom b2\). Thus the sum of endpoint positions
modulo two is fixed by the final pair. The number of moves on \(X\)
has the parity of its energy, which fixes the remaining exponent
parity in \eqref{up}.

Write \(c_i=a_{2i}\). The same three rows as above give the following
lists, cut at the midpoint. In each row \(c_i+c_{B-1-i}=c_B\).
They follow from \eqref{up} on the tail by summing
\([q^{2(i-m-x-\epsilon_Z)}]f_C(q)^2\) over its vacancies on both
boards, as in the proof.
\begin{center}
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{cr|rrrrrrrrrr}
\toprule
 row&\(i\)&\multicolumn{10}{c}{\(c_i\) in increasing order}\\
\midrule
 1&\(0\text{--}9\)&1&0&0&0&0&0&14&0&0&0\\
 &\(10\text{--}19\)&20&9&36&0&42&24&109&38&224&67\\
 &\(20\text{--}28\)&316&276&724&437&1232&926&2023&1742&2906&\\
 \midrule
 2&\(0\text{--}9\)&1&0&0&0&0&0&14&0&0&0\\
 &\(10\text{--}19\)&28&15&40&\(-6\)&100&46&321&98&390&298\\
 &\(20\text{--}25\)&1072&758&1646&1258&3143&2560&&&&\\
 \midrule
 3&\(0\text{--}9\)&1&0&0&0&0&0&0&42&0&4\\
 &\(10\text{--}19\)&4&4&174&227&190&380&388&1020&960&2454\\
 &\(20\text{--}27\)&1430&4532&6083&4870&13660&13583&20448&23040&&\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The constants \(c_B\) are \(5760,6912,46080\), respectively.
Indeed each coefficient of \(f_C(q)^2\) eventually occurs with two
choices of vacancy, giving \(2N_\mu(1)\). In row one the only
pairs \(i<j\) with \(j-i>11,\ c_i>c_j\) are \((0,13)\) and
\((44,57)\). The first gives coefficient \(-1\) in degree \(26\)
at \(d=13\). Row two has \(c_{13}=-6\). Row three has no inversion
at distance greater than eight, although \(N_\mu\) itself has
coefficient \(-278\) at degree \(34\).

\subsection{A repeated largest part}\label{giantblock}

Fix \(k\ge2\) and a nonempty tail \(\mu\) of size \(m\).
In type \(D\) assume \(k+\ell(\mu)\) is even. Put
\[
 F_d=N^\delta_{(d^k,\mu)}\qquad(d>m).
\]
We give a finite test for which residue classes of \(d\) contain
infinitely many positive examples. Within each such residue class
all sufficiently large examples are positive.
Eventual failure can leave positive lengths even above \(m\).
In Example~\ref{earlyrepeat}, with \(m=8\) and \(k=2\), both
residues fail eventually but \(9\) and \(10\) are positive lengths.
Section~\ref{families} describes all exceptions below the bound.

Use the coefficients \(f_C(q)\) of \eqref{up} after processing
\(\mu\). Let \(U_C\) be the list of heights \(m+x+\epsilon_Z\)
of empty sites \(x\) on the two boards, distinguishing sites
even at equal heights. Write \(h_C(z)\) for the multiplicity
of height \(z\). Thus \(0\le h_C(z)\le2\), it is zero for
\(z<0\), and it is two for \(z\ge H=2m+1\). In sums over these
sites we write \(z\) also for the height of a site. Define
\begin{align*}
 b_C(t)&=\kappa_\delta^{-1}[q^{2t}]f_C(q)^2,\qquad
 V_g(a)=\sum_C\sum_{t\equiv a\bmod g} b_C(t),\\
 A_j&=\sum_C\sum_{z\in U_C} b_C(j-kz),\\
 D_j&=\frac{k^2}{1+\mathbf1_{k=2}}
       \sum_C\sum_{\substack{z,w\in U_C\\z\ne w}}
          b_C(j-(k-1)z-w).
\end{align*}
In particular \(z\ne w\) means distinct sites.

\begin{theorem}\label{repeatedtest}
For a fixed residue \(a\bmod k\), each of the following two
assertions is equivalent to conditions \textup{(i)--(iii)} below.
\begin{itemize}
\item Infinitely many \(d\equiv a\bmod k\) give positive classes.
\item All sufficiently large \(d\equiv a\bmod k\) give positive classes.
\end{itemize}
The three conditions are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(F_{m+1},\ldots,F_{m+k^2+1}\) have only even powers of \(q\).
\item \(A_j\ge0\) for every \(j\ge0\).
\item \(D_j+2V_k(j-a)\ge0\) for every \(j\ge0\).
\end{enumerate}
In the last two conditions it suffices to check
\(0\le j<L_\delta(\mu)+kH+k(k-1)\).
More precisely, put \(r=k+\ell(\mu)\) and let \(D_*=O_r(m+1)\)
be the threshold in \eqref{linearcut} below. For each individual
\(d\ge D_*\) with \(d\equiv a\bmod k\) we have
\[
 F_d\in\NN[q]\quad\Longleftrightarrow\quad
 \text{conditions \textup{(i)--(iii)} hold for \(a\).}
\]
\end{theorem}

\begin{proof}
Write \(L=L_\delta(\mu)\). The \(b_C(t)\) vanish outside
\(0\le t\le L\), since in \eqref{up} a step of size \(b\) after energy \(u\)
has upper endpoint at most \(u+b-1\), hence exponent at most
\(2u+b-1+\delta\).
Also
\[
 V_1(0)=\frac1{2\kappa_\delta}
             \sum_C\big(f_C(1)^2+f_C(-1)^2\big)>0 ,
\]
since the state with a single row on one board has a unique path.
For \(j\ge L+kH\), \(A_j=2V_k(j)\), and
\[
 D_{j+k(k-1)}-D_j=\frac{4k^3}{1+\mathbf1_{k=2}}V_1(0).
\]
Indeed at fixed \(x=j-t\ge kH\) the count for ordered sites is
\(\sum_{(k-1)z+w=x}h_C(z)h_C(w)\) over nonnegative heights,
less \(\mathbf1_{k\mid x}h_C(x/k)\). Replace both multiplicities
by two. The correction from \(z<H\) is constant, the one from
\(w<H\) depends only on \(x\bmod (k-1)\), and these ranges are
disjoint. The count with both multiplicities two increases by
\(4k\) over the stated period. This proves the finite bounds.

\paragraph{Counting the moves.}
On each board each residue class modulo \(d\) is initially
occupied up to a last site, since a downward move of length \(d\)
would give negative energy. These are the packed runners of Section~\ref{shifts}
\cite[Lemma~2.2 and \S\S2.5--2.6]{Fayers}.
The possible first vacancies on the runners are the tagged list
\[
                   R_C(d)=U_C\setminus(U_C+d),
\]
where shifts preserve the board. Each final state determines its
initial \(C\) by packing every runner again. The successive moves
on a runner add individual boxes of a partition, and adding
the box in row \(i\), column \(j\), gives target height
\(z+d(j-i)\) when its first vacancy had height \(z\).
This follows by numbering the sites from the first vacancy and
using the occupied positions \(\rho_i-i\) on that runner.
The ribbon signs agree by \cite[Proposition~3]{Wildon}.
For the complete signs in our two-board convention, order
the exterior basis by runners on a sufficiently large finite
interval. In this order each step interchanges neighboring
occupation and vacancy, and the number of moves on each board
is fixed.

Let \(\Gamma=(\gamma_1,\ldots,\gamma_l)\) run over ordered lists of
nonempty partitions of total size \(k\), where \(t_i=|\gamma_i|\).
Write \(c_\Sigma(\gamma)=\sum_{(i,j)\in\gamma}(j-i)\), and let
\(p(\gamma)\) count the ways to add the boxes one at a time.
Set
\[
 s(\Gamma)=\binom k2+\sum_i c_\Sigma(\gamma_i),\qquad
 w(\Gamma)=\frac{(k!)^2}{l!}\prod_i
                   \left(\frac{p(\gamma_i)}{t_i!}\right)^2 .
\]
With \(Y=q^{2d}\) the runner formula is
\begin{equation}\label{runnerblock}
 F_d=\frac1{\kappa_\delta}\sum_C f_C(q)^2
       \sum_\Gamma w(\Gamma)Y^{s(\Gamma)}
       \sum_{\substack{z_1,\ldots,z_l\in R_C(d)\\
                       \text{distinct sites}}}
                         q^{2\sum_i t_i z_i}.
\end{equation}
Indeed the successive prefix energies supply \(d\binom k2\)
beyond the \(m\) already included in the heights. The interleavings
of the moves give the multinomial coefficient. After squaring we
divide by \(l!\) for the order of the used runners.

By inclusion and exclusion on coincident runner choices the inner
sum is a polynomial in \(Y\) of degree at most \(k\) over
\(\mathbb Q(q)\). Each block of equal choices of total size \(b\)
gives the factor
\((1-Y^b)\sum_{z\in U_C}q^{2bz}\).
The series here is rational by the constant tail of \(h_C\).
Since \(0\le s(\Gamma)\le k(k-1)\), the whole formula is a
polynomial in \(Y\) of degree at most \(k^2\).
Write this polynomial as \(\mathcal F(q,Y)\). Its difference under
\(q\mapsto-q\) has the same degree bound in \(Y\). The \(k^2+1\)
values \(q^{2d}\) in test \textup{(i)} are distinct in \(\mathbb Q(q)\).
Hence \textup{(i)} holds exactly when \(\mathcal F(q,Y)\) is even
in \(q\), in which case every \(F_d\) has only even powers of \(q\).

\paragraph{A cutoff and a bound on the tail amplitudes.}
Write \(p=\ell(\mu)\), \(r=p+k\), and set
\[
 V=V_1(0),\qquad B_0=\sum_{C,t}|b_C(t)|,\qquad
 W_k=\sum_\Gamma w(\Gamma),\qquad R=2^p(p!)^2 .
\]
All sums over \(\Gamma\) use the ordered lists of \eqref{runnerblock}.
We may take the following constants.
\begin{equation}\label{linearcut}
 \begin{gathered}
 E=2^{k+8}(r+1)^3 R(1+W_k),\qquad
 c_\theta=\left(\frac{\theta}{2k^2}\right)^{k-1}
       \quad(0<\theta\le\tfrac12),\\
 \eta=\frac{c_{1/2}}{8E},\qquad
 D_*=\left\lceil\frac{4E(m+1)}{c_\eta}\right\rceil .
 \end{gathered}
\end{equation}
For given \(p,k\), only the factor \(m+1\) in \(D_*\) depends on
the sizes of the parts of the tail.

We first show that \(B_0\le RV\). After \(i\) moves there are at most
\(i\) nonnegative particles and \(i\) negative holes on the two
boards together. A downward move of any fixed length \(b\) uses
a nonnegative source or a negative target, so there are at most
\(2i\) choices. The upward count exceeds the downward count by
\(2b\), by the occupancy sum of Section~\ref{norms}. The total
number of paths through the tail is therefore bounded, using
\(2b+2i\le 2b(i+1)\), by
\(p!\prod_{i=1}^p(2\mu_i)\). At most \(2^pp!\) of these end at a
given \(C\), by tracing them backwards. If \(n_C\) paths end at \(C\), the sum of
absolute coefficients of \(f_C^2\) is at most \(n_C^2\). Using
\(\sum_C n_C^2\le(\max_C n_C)\sum_C n_C\) gives
\[
 B_0\le R\kappa_\delta^{-1}\prod_i(2\mu_i)\le RV.
\]
The last inequality follows by applying the norm bound in the proof
of Lemma~\ref{separate} to the tail, whose equal lengths occur
consecutively. At each of \(v=1,\mathrm i\) the squared norm
\(\sum_C |f_C(v^2)|^2\) is at least \(\prod_i(2\mu_i)\).
Average the two bounds and divide by \(\kappa_\delta\) to get
the inequality for \(V\), even when the tail itself does not
index a class.

\paragraph{Necessity for a single large length.}
Fix \(d\ge D_*\) with \(d\equiv a\bmod k\). We have
\(d>L+kH+k^2\) by \(L\le2rm\) and \eqref{linearcut}.
Before substituting \(Y=q^{2d}\), clear the denominators of
\(\mathcal F(q,Y)\) by multiplying by
\[
 Q(q)=\prod_{b=1}^k(1-q^{2b})^{\lfloor k/b\rfloor}.
\]
Indeed a block of total size \(b\) gives the vacancy series with
denominator \(1-q^{2b}\) and numerator of degree at most \(2bH\).
There are at most \(\lfloor k/b\rfloor\) such blocks and their
sizes over all blocks sum to \(k\). Since \(\deg Q\le 2k^2\), the
cleared coefficients have \(q\)-degrees at most \(2(L+kH+k^2)\).
After substitution the different powers of \(Y\) have disjoint
degree ranges. If \(F_d\) is positive, it has only even powers of
\(q\) by Lemma~\ref{separate}. The same holds for \(QF_d\), so
each coefficient of \(Q\mathcal F\) in \(Y\) is even in \(q\).
Since \(Q\) is even and nonzero, \textup{(i)} follows.

For \(l\) used runners the minimum of \(s(\Gamma)\) is
\[
          s_l=\binom k2-\binom{k-l+1}2 .
\]
Equality requires a column of \(k-l+1\) boxes and \(l-1\)
single boxes. Indeed the least content for size \(b\) is
\(-\binom b2\) at the column, and the sum of the binomial
coefficients of the sizes is maximized by concentrating all
excess boxes on one runner. A noncolumn partition of size \(k\)
has content at least \(1-\binom{k-1}2\), by applying the
same bound to its columns, with a positive offset for every
box beyond the first column.
Consequently for \(0\le j<s_2d=(k-1)d\) the coefficient
\([q^{2j}]F_d\) is \(A_j\). Only a column on one runner occurs,
and all its relevant heights are less than \(d\).
For every \(0\le v<d\) we have
\begin{equation}\label{seam}
              [q^{2((k-1)d+v)}]F_d=2V_k(v-a)+D_v .
\end{equation}
Indeed a contributing one-runner column has height
\(((k-1)d+v-t)/k\) in \([H,d)\), and \(t\equiv v-a\bmod k\).
The minimum two-runner terms need only heights below \(d\), and
their weights summed over the orders of the shapes give the factor
in \(D_v\). All other shapes start at \(kd\) or later. The finite
checks for \textup{(ii)} and \textup{(iii)} have indices less than
\(d\), so failure of either gives a negative coefficient at this
very length.

\paragraph{A uniform estimate away from a transition.}
Assume all three conditions. Then \(V_k(a')\ge0\) for every
residue \(a'\), by the tail of \(A_j\). Hence \(V_g\ge0\)
whenever \(g\mid k\), by summing residues.
Let \(T_l(j)\) be the contribution of lists with exactly \(l\)
runners to \([q^{2j}]F_d\), and put \(T_{\le l}=\sum_{h=1}^l T_h\).
For \(2\le l\le k\) we claim
\begin{equation}\label{awaygroup}
 T_{\le l}(j)\ge \tfrac12 c_\theta V d^{l-1}
 \quad\text{if}\quad
 \theta d\le j-s_ld\le(k-\tfrac12)d,\qquad
 \theta\in\{\eta,\tfrac12\}.
\end{equation}

Fix one list \(\Gamma\) of length \(l\ge2\), let
\(g=\gcd(t_1,\ldots,t_l)\), and write \(P_d(y)\) for the number
of integer solutions of
\[
       \sum_i t_i z_i=y,\qquad 0\le z_i<d .
\]
Its generating polynomial is
\[
     \sum_y P_d(y)z^y=\prod_{i=1}^l\frac{1-z^{dt_i}}{1-z^{t_i}}.
\]
Expanding the numerator expresses this count as a signed sum of
translates of the vector partition function for the one-row matrix
\((t_1,\ldots,t_l)\). For the general chamber structure of these
functions see Sturmfels \cite{Sturmfels}. We need an explicit error
bound for comparing these translates. Put \(x=j-ds(\Gamma)\).
For \(x<0\) the list contributes zero. Otherwise let \(a_0\) be the
least nonnegative residue of \(x\) modulo \(g\). The contribution
to \(T_l(j)\), divided by \(w(\Gamma)\), equals
\begin{equation}\label{cubeshift}
 \begin{gathered}
  2^l V_g(x)P_d(x-a_0)+\mathcal E,\\
  |\mathcal E|\le B_0\left[\left(8lH+2\binom l2\right)(2d)^{l-2}
           +2^{l+2}kL\,d^{l-2}\right].
 \end{gathered}
\end{equation}
To see this, fix \(C,t\) with \(b_C(t)\ne0\). We count the choices
of distinct sites of weighted height \(x-t\). Only \(t\equiv a_0\bmod g\)
can occur. Ignoring coincidences and replacing the tagged heights
by two copies of \(0,\ldots,d-1\) gives \(2^l P_d(x-t)\).
The sum of absolute multiplicity differences between the
tagged heights and two copies of \([0,d-1]\) is at most \(4H\).
Indeed the former have multiplicity \(h_C(z)-h_C(z-d)\), and
\(h_C\) differs from \(2\mathbf1_{z\ge0}\) by at most \(2H\)
in the sum of absolute differences.
Changing one coordinate at a time, a prescribed height allows at
most \(2(2d)^{l-2}\) completions. The same bound holds for a
specified coincident pair, by treating that pair as one coordinate.
For \(t\equiv a_0\bmod g\) the shift from \(x-t\) to \(x-a_0\) is
realized by a translating vector of sum of absolute coordinates
at most \(2kL\). To see this, first represent \(g\bmod t_1\)
by additions of the remaining weights. They generate the multiples
of \(g\) modulo \(t_1\), and in this finite group inverses can be
replaced by repeated additions. A shortest path uses at most
\(t_1-1\) additions, since it repeats no residue. Correcting with
\(t_1\) takes at most \(k\) copies with sign. Multiply this vector
by \((t-a_0)/g\), of absolute value at most \(L\). Each unit of
boundary width at either end costs at most \(d^{l-2}\) solutions
in the untagged cube. Including the factor \(2^l\), weighting by
\(b_C(t)\) and summing gives \eqref{cubeshift}.

Every main term is nonnegative since \(g\mid k\) and
\(V_g\ge0\). Take one list attaining \(s_l\). Its gcd is one
and \(w(\Gamma)=(k!/(k-l+1)!)^2/l!\ge1\). Put \(u=j-s_ld\).
Leave a singleton coordinate to be determined and choose the
other \(l-1\) coordinates within \(\theta d/(2k^2)\) of \(u/k\).
The last differs from \(u/k\) by at most
\((k-1)\theta d/(2k^2)\), so all lie in \([0,d)\).
Each free interval contains at least \(\theta d/(2k^2)\) integers,
since \(d\ge D_*\) gives \(\theta d/(2k^2)\ge1\). As
\(l\le k\), the chosen list contributes a main term of at least
\(c_\theta V d^{l-1}\).

For \(h<l\) a list of length \(h\) contributes at most
\(2w(\Gamma)B_0(2d)^{h-1}\) in absolute value, by solving for the
last height. Thus the total possible loss from these lists and the
errors in \eqref{cubeshift} is bounded by
\[
 W_k B_0(2d)^{l-2}\bigl(8lH+l(l-1)+16kL+2\bigr)
 \le EV(m+1)d^{l-2},
\]
using \(B_0\le RV,\ H\le2(m+1),\ L\le2rm,\ l\le k\le r\).
By \eqref{linearcut} this is at most half the main lower bound,
which proves \eqref{awaygroup}.

\paragraph{The first coefficients after a transition.}
For \(0\le u=j-s_ld<d\) only the lists attaining \(s_l\)
occur in \(T_l(j)\). We need the stronger lower bound
\begin{equation}\label{edgegroup}
     T_l(j)\ge -EV(1+u)^{l-2}\qquad(2\le l\le k).
\end{equation}
The absence of a factor \(m+1\) here is essential. Put
\[
 G_C(X)=\sum_{z\ge0}h_C(z)X^z,\qquad
 G_*(X)=\frac{2X^m}{1-X},\qquad
 \beta_C(X)=\sum_{t\ge0} b_C(t)X^t .
\]
The sum of absolute coefficients of \(G_C-G_*\) is at most
\(2p+1\). Throughout this comparison use the same offset
\(m\) in the height of a vacancy, even before the tail is complete.
The vacuum profile is \(G_*-\delta X^m\). Each of the \(p\) tail
moves deletes one vacancy and inserts one.

Fix a minimum list of sizes \(t_1,\ldots,t_l\).
All relevant heights are below \(d\), where the runner list
agrees with the vacancy list. Before excluding coincident sites,
the height series through degree \(u\) is therefore given by
\(\prod_i G_C(X^{t_i})\). Compare this product with
\begin{equation}\label{profilecompare}
  2^{l-1}G_C(X^k)\,
       \frac{1-X^k}{\prod_i(1-X^{t_i})}.
\end{equation}
The two expressions agree with \(G_*\) in place of \(G_C\),
since \(\sum t_i=k\). After multiplying \eqref{profilecompare}
by \(\beta_C(X)\) and summing over \(C\), the result is nonnegative
coefficientwise. Indeed \(\sum_C \beta_C(X)G_C(X^k)=\sum_j A_jX^j\)
is nonnegative by \textup{(ii)}, and a singleton denominator cancels
against \(1-X^k\) to give \(1+\cdots+X^{k-1}\).

For every degree between zero and \(u\), replacing the factors in
the product one at a time by the common profile costs at most
\[
 l(2p+1)2^{l-1}(1+u)^{l-2}
\]
in absolute coefficient difference. Once the term from the changed
factor is fixed, \(l-2\) heights are free and the last is determined.
Replacing the profile in \eqref{profilecompare} costs at most
\(k(2p+1)2^{l-1}(1+u)^{l-2}\), using the singleton cancellation.
Excluding a given coincident pair costs at most
\(2^{l-1}(1+u)^{l-2}\), by merging its two coordinates.
Summation with the weights and tail coefficients thus costs at most
\[
 W_k B_0\,2^{l-1}\left((l+k)(2p+1)+\binom l2\right)(1+u)^{l-2}
 \le EV(1+u)^{l-2}.
\]
This proves \eqref{edgegroup}.

\paragraph{Combining the ranges.}
The center of \(F_d\) in the \(q\)-degree is
\(L_\delta((d^k,\mu))=k^2d+L+2km-k(1-\delta)\).
By symmetry it suffices to consider \(2j\) at most this large.
For \(j<s_2d\) we have \([q^{2j}]F_d=A_j\ge0\).
Otherwise take the largest \(l\) with \(s_ld\le j\), and put
\(u=j-s_ld\). We have \(u\le(k-\tfrac12)d\). For \(l<k\)
use \(s_{l+1}-s_l=k-l\). For \(l=k\) use
\(u\le kd/2+(L+2km)/2\) and \(d\ge D_*\).
If \(u\ge\eta d\), use \eqref{awaygroup}. If \(u<\eta d\) and
\(l=2\), use \eqref{seam} and \textup{(iii)}.
In the remaining case \(l\ge3\) we have
\[
 d\le j-s_{l-1}d=(k-l+1)d+u\le(k-\tfrac12)d .
\]
By \eqref{awaygroup} with \(l-1\) and \(\theta=1/2\), the lower
groups supply at least \(c_{1/2}Vd^{l-2}/2\). Since
\(1+u\le2\eta d\) and \(l-2\ge1\), the loss in \eqref{edgegroup}
is at most \(2E\eta V d^{l-2}=c_{1/2}V d^{l-2}/4\).
Thus all even coefficients are nonnegative, and the odd ones vanish
by \textup{(i)}. This proves the assertion for every \(d\ge D_*\).
The two equivalences follow since every residue class is infinite.
\end{proof}

\begin{example}\label{runnerexample}
For \(\mu=(1)\), \(d=4\) in type \(B\), the two initial states
have one box in \(X\) or \(Y\) respectively. Their coefficients
are \(q\) and \(-1\). The vacancy multiplicities and the resulting
eight runner heights are
\[
\begin{array}{c|c|l}
 C&(h_C(0),h_C(1),h_C(2),h_C(3),\ldots)&R_C(4)\\\hline
 C_X&(0,2,1,2,2,\ldots)&1,1,2,3,3,4,4,6\\
 C_Y&(1,0,2,2,2,\ldots)&0,2,2,3,3,4,5,5 .
\end{array}
\]
For example the height \(1\) of \(C_X\) occurs on \(X\) at
\(x=-1\) and on \(Y\) at \(x=0\). These are distinct sites.
For \(k=2\) the first four entries \(A_0,A_1,A_2,A_3\) are
\(1,0,0,2\). At \(j=4\) the one-column term contributes two,
both from \(C_Y\). There is no pair of distinct sites at height
zero to contribute a two-runner term. This gives
\(N_{(4,4,1)}(q)=1+2q^6+2q^8+O(q^{10})\).
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.71cm,y=.71cm,font=\small,>=Stealth]
 \foreach \i/\txt in {0/packed,1/one box,2/three boxes}{
   \draw[black!40] (-2.4,-1.5*\i)--(2.4,-1.5*\i);
   \node[left] at (-2.65,-1.5*\i){\txt};
   \foreach \j in {-2,...,2} \draw[ink,fill=white] (\j,-1.5*\i) circle (2.5pt);
 }
 \foreach \j in {-2,-1}\fill[ink] (\j,0)circle(2.6pt);
 \foreach \j in {-2,0}\fill[ink] (\j,-1.5)circle(2.6pt);
 \foreach \j in {-1,1}\fill[ink] (\j,-3)circle(2.6pt);
 \draw[accent,thick,->](-1,.15) to[bend left=60] (0,.15);
 \draw[accent,thick,->](-2,-1.35) to[bend left=60] (-1,-1.35);
 \draw[accent,thick,->](0,-1.35) to[bend left=60] (1,-1.35);
 \foreach \j in {-2,...,2}\node[below=3pt] at (\j,-3){\(\j\)};
 \begin{scope}[shift={(5.7,-.15)}]
  \foreach \i/\j/\n in {0/0/0,1/0/1,0/1/-1}{
   \draw[draw=accent,fill=accent!10] (1.25*\i,-1.25*\j)rectangle ++(1.25,-1.25);
   \node at (1.25*\i+.625,-1.25*\j-.625) {\(\n\)};
  }
  \node[below] at (1.25,-2.8){\(\gamma=(2,1)\)};
 \end{scope}
\end{tikzpicture}
\caption{A single runner with first vacancy of height \(z\).
Position \(i\) has height \(z+id\). After the first box the two
arrows can be taken in either order. The entries of the diagram
are contents, so \(p(\gamma)=2\) and \(c_\Sigma(\gamma)=0\).}
\label{fig:runner}
\end{figure}

\paragraph{A uniform obstruction for high multiplicity.}
Write \(L=L_\delta(\mu)\) and
\[
           U_z(q)=\frac1{\kappa_\delta}
                    \sum_C h_C(z)f_C(q)^2 .
\]
If \(k>L\), \(k\ge2\) and \(d>m\), positivity of
\((d^k,\mu)\) forces every \(U_z\) for \(0\le z\le m\)
to have nonnegative coefficients and only even powers.
In particular the same holds for
\(\kappa_\delta^{-1}\sum_C f_C(q)^2\). Thus whenever \(\mu\)
itself indexes a class, no nonpositive tail can be made positive
by adjoining more than \(L\) copies of any part larger than its size.

Indeed two distinct vacant sites of heights \(z,w\) satisfy
\(z+w\ge m+\delta\). On different boards the two vacant positions
are bounded below by the negatives of the respective energies.
On one board of shape \(\rho\), the vacant positions in increasing
order are \(i-1-\rho'_i\), \(i\ge1\), by Section~\ref{shifts}.
The first two have sum at least \(1-m\).
Hence in \eqref{runnerblock} all terms except the column on
one runner start at degree at least
\[
             2((k-1)d+m+\delta)\ \ge\ 2(km+L).
\]
Indeed for two or more runners,
\(s(\Gamma)\ge\binom{k}{2}-\sum_i\binom{t_i}{2}\ge k-1\),
since a column minimizes the content sum at fixed size.
On one runner a noncolumn has \(s(\Gamma)\ge k\) because the shape
\((2,1^{k-2})\) minimizes the content sum among noncolumns,
as moving a removable box outside the first column to a new
bottom row decreases that sum. Finally
\((k-1)(d-m)+\delta\ge L\). The blocks \(q^{2kz}U_z\) of the column do not overlap
since \(k>L\), and every height \(z\le m\) is below \(d\).
Thus each coefficient of \(U_z\) below degree \(2L\) occurs
unchanged in \(F_d\). At degree \(2L\) of \(U_z\) the coefficient is a sum
of squares of the degree-\(L\) coefficients of \(f_C\), with
nonnegative multiplicities and the common divisor \(\kappa_\delta\).

Finally transpose both diagrams and interchange the boards.
The reflected path replaces a move \(x\to y\) of length \(b\)
by \(-1-y\to-1-x\). Its sign changes by \((-1)^b\), from
the complementary intervening occupations and the color change.
The two exponents in \eqref{up} sum to \(2r+b-1+\delta\)
when the prefix energy is \(r\). Consequently for the reflected
state \(C^*\) one has \(f_{C^*}(q)=(-1)^m q^L f_C(q^{-1})\).
Vacancies become occupied sites, so
\(h_C(z)+h_{C^*}(2m-1+\delta-z)=2\). Taking \(z=m\) yields
\[
       U_m(q)+q^{2L}U_{m-1+\delta}(q^{-1})
               =\frac2{\kappa_\delta}\sum_C f_C(q)^2 ,
\]
as claimed.

\subsection{Letting the multiplicity grow}\label{manyblocks}

Keep the nonempty tail \(\mu\) fixed and call \(k\ge2\) admissible
if it meets the parity restriction in type \(D\). We use the
notation of Theorem~\ref{repeatedtest}, with \(L=L_\delta(\mu)\). Group initial states by
their entire height profile \(h_C\), determined by its entries
at \(0,\ldots,H-1\). Set
\[
 a_z(t)=\sum_C b_C(t)h_C(z),\qquad
 T_z=\sum_t a_z(t),
\]
and, for nonnegative \(Z,r\), set
\[
 B_{Z,r}=2\sum_{z<Z}T_z+
 \sum_{C,t} b_C(t)h_C(Z)
 \big(h_C(r-t)-\mathbf1_{r-t=Z}\big),
\]
where the first sum starts at zero.

\begin{theorem}\label{manyblocktest}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Infinitely many admissible \(k\) admit infinitely many
positive lengths \(d>m\).
\item For every sufficiently large admissible \(k\), all sufficiently
large \(d\) give positive classes. The threshold for \(d\) may depend
on \(k\).
\item Each of the following finite conditions holds.
\begin{itemize}
\item \(\sum_{C:h_C=h} f_C(q)^2\) has only even powers for each profile \(h\).
\item \(a_z(t)\ge0\) for \(0\le z\le H\), \(0\le t\le L\).
\item \(B_{Z,r}\ge0\) for \(0\le Z<H\), \(0\le r<L+H\).
\end{itemize}
\end{enumerate}
In fact \textup{(iii)} gives the conclusion in \textup{(ii)}
for every admissible \(k\ge L+H+1\).
\end{theorem}

\begin{proof}
First we prove a stronger assertion concerning parity. If at one
fixed \(d>m\) the traces are even for an unbounded set of admissible
multiplicities, then the first test of \textup{(iii)} holds.

Fix this \(d\). For a finite nonempty multiset \(R\) of nonnegative
runner heights let \(K_k(R)\) denote the inner runner sum in
\eqref{runnerblock}, with \(K_0=1\). Equivalently assign a partition,
possibly empty, to each tagged runner. The weight is the square of
the number of ways to add all the boxes in succession, times
\[
 q^{2(ds+\sum_i |\gamma_i|z_i)},\qquad
 s=\binom k2+\sum_i c_\Sigma(\gamma_i).
\]
Suppose for a finite collection of such multisets and fixed
polynomials \(P_C(q)\) that
\begin{equation}\label{blockzero}
 \sum_C P_C(q)K_k(R_C)=0
\end{equation}
for every \(k\) in an unbounded set.
Let \(z\) be the least height across these multisets, with
multiplicity \(n_C\) in \(R_C\). For \(n_C>0\) let \(R'_C\)
be obtained by replacing one copy of \(z\) by \(z+d\).
We claim that
\begin{equation}\label{blockdown}
 \sum_{C:n_C>0} P_C(q)n_C K_r(R'_C)=0
                 \qquad(r\ge0).
\end{equation}

Fix \(r,j\ge0\). In \eqref{blockzero} extract the coefficient at
\(2(k-r)(rd+z)+j\), divide by \(\binom{k}{r}^{2}\), and let \(k\)
tend to infinity through the given set. If the longest column
in a runner assignment has length \(k-b\), the column lengths
\(u_i\) on all runners give
\[
 s\ge\tfrac12(k^2-\sum_i u_i^2)\ge kb/2,
\]
since all offsets of columns beyond the first are nonnegative.
Comparing \(2ds\) with the extracted degree gives
\(b\le 2r+2z/d+o(1)\), so only bounded \(b\) can enter. The longest column is now unique.
If its runner has height \(y\), delete the column and shift the
remaining boxes on its runner one column to the left, replacing
that runner's height by \(y+d\). The exponent before deletion equals
\[
 2(k-b)(bd+y)+\text{the exponent of the residual assignment}.
\]
Indeed the removed column has content \(-\binom{k-b}2\),
and the height change compensates the lost content of the
shifted boxes. For fixed \(b,d\) there are only finitely many
residual assignments. Each residual path has at most \(\binom kb\)
interleavings with the deleted column, and at least
\(\binom{k-b}b\), by putting the first \(b\) column boxes first.
Every residual assignment is allowed once \(k\ge2b+1\).

For fixed \(b,d\) the residual coefficients are bounded. After
normalization the total contribution for \(b<r\) is
\(O(k^{2b-2r})\) for each such \(b\), and
\(b>r\) cannot enter for large \(k\) since \(y\ge z\).
For \(b=r\), only \(y=z\) can enter. The ratio
\(\binom{k-b}{b}/\binom{k}{b}\) tends to one, so the limiting
weight is just the squared
residual path count. There are \(n_C\) choices of marked runner.
This proves \eqref{blockdown} coefficient by coefficient.

Apply \eqref{blockzero} with \(P_C=f_C(q)^2-f_C(-q)^2\) and
\(R_C=R_C(d)\). The increasing list of all heights
\(y+id\), \(y\in R_C\), \(i\ge0\), with repetitions, is exactly
the vacancy list \(U_C\). Passage to \(R'_C\) deletes its least
entry. Thus iterating \eqref{blockdown} selects successively the
entries of the lexicographically least vacancy list, dropping all
states that disagree at the current entry. There are finitely
many different lists, so a finite positive number of steps
isolates one profile. For this profile all the multiplicity
factors are identical positive integers since the runner
multiset is determined by the list. The multiplicity at \(y\)
is \(h_C(y)-h_C(y-d)\). Taking \(r=0\) gives
\(\sum_{C:h_C=h} P_C=0\) for that profile. Its contribution to
\eqref{blockzero} vanishes identically. Remove it and repeat
to prove the first test for every profile.

These iterations use the formal sums \(K_r\) for every \(r\ge0\),
without a type \(D\) parity restriction on the residual sizes.
Under \textup{(i)}, for each indicated \(k\) at least one residue
class of lengths succeeds infinitely often. The interpolation
in Theorem~\ref{repeatedtest}
gives evenness at any fixed \(d>m\) for the indicated multiplicities,
so the stronger assertion applies. Conversely the first test
ensures evenness for every admissible \(k\) and every \(d>m\)
by grouping the runner formula by profile.

It remains to analyze the inequalities for \(k\ge L+H+1\).
As \(k>L\), the indices \(kz+t\) with \(0\le t\le L\) do not
overlap, so the condition on \(A\) is exactly the second test.
Assume it holds. Write \(j=(k-1)Z+r\), \(0\le r<k-1\).
In \(D_j/k^2\), fixing the first height \(z\) leaves the
second height \(w=(k-1)(Z-z)+r-t\). Terms with \(z>Z\)
vanish. For \(z<Z\) one has \(w\ge H\), so at fixed \(t\) their
sum is \((2-\mathbf1_{w=z})a_z(t)\ge0\). The same holds when
\(z=Z\) and \(r\ge L+H\). When \(z=Z\ge H\) the sum at fixed
\(t\) is \(2a_w(t)-\mathbf1_{w=Z}a_Z(t)\ge0\), extending
\(a_w(t)\) by zero for negative \(w\).
Thus only \(Z<H,\ r<L+H\) can give a negative value, and here
\(D_j/k^2=B_{Z,r}\). If any such value is negative, no residue
works for sufficiently large \(k\), as \(2V_k\) is bounded by
\(2B_0=2\sum_{C,t}|b_C(t)|\), whereas \(k^2|B_{Z,r}|>2B_0\)
eventually for any fixed negative entry. Otherwise all residues work, since
\(V_k(a)=\tfrac12\sum_{t\equiv a\bmod k}a_H(t)\ge0\) by
\(h_C(H)=2\) and the second test.
Theorem~\ref{repeatedtest} now gives both implications,
and \textup{(ii)} implies \textup{(i)} directly.
\end{proof}

\begin{example}
For the tail \((1)\) in Example~\ref{runnerexample} the two
\(b_C\) are point masses of weight one at \(1\) and \(0\).
Each summand \(h_C(Z)(h_C(r-t)-\mathbf1_{r-t=Z})\) is nonnegative,
since it counts ordered pairs of distinct sites. Thus the three
finite tests hold termwise. The general theorem gives eventual
positivity. For this tail all lengths \(d>1\) actually work at
every multiplicity, by Proposition~\ref{strictblocks}.
The following family shows how this behavior can fail for a tail
whose parts do not satisfy that condition.
\end{example}

\subsection{When a third copy restores positivity}\label{blockexample}

\begin{theorem}\label{threecopies}
In type \(B\) or \(C\), for all integers \(d>6\) and \(k\ge1\),
\[
         (d^k,3,1,1,1)\ \text{is positive}
                 \quad\Longleftrightarrow\quad k\in\{1,3\}.
\]
For \(k=2\) its coefficient in degree \(26\) is \(-4\).
For every \(k\ge4\) its coefficient in degree \(6k+14\) is
\(-2\).
\end{theorem}

\begin{proof}
Put \(t=q^2,\ Y=t^d\). In the notation of
Section~\ref{giantblock}, use \(\mu=(3,1,1,1)\), \(m=6\),
\(L=18\), \(H=13\).

Each \(f_C(q)^2\) is a polynomial in \(t\) by the odd-part
argument in Section~\ref{giant}. Write
\[
B_C(t)=f_C(q)^2,\quad U_C(t)=\sum_{z\ge0}h_C(z)t^z,\qquad
 [a_1,\ldots,a_l]=\sum_C B_C(t)\prod_i U_C(t^{a_i}).
\]

For any series \(P\) put \(P_j=[t^j]P\), with \(P_j=0\) if \(j<0\).
We give the finite identities for this tail before treating the
three ranges of \(k\). Set
\begin{equation}\label{bracketnum}
 \begin{aligned}
 P_C(t)&=(1-t)U_C(t)=\sum_{z=0}^{13}(h_C(z)-h_C(z-1))t^z,\\
 R_{a_1,\ldots,a_l}(t)&=\sum_C B_C(t)\prod_i P_C(t^{a_i}),
 & [a_1,\ldots,a_l]&=\frac{R_{a_1,\ldots,a_l}(t)}
                                      {\prod_i(1-t^{a_i})}.
 \end{aligned}
\end{equation}

For a short derivation of the numerators, after the first three
single boxes the possible states are the ten pairs \((\alpha,\beta)\)
of total size three. Write \(p(\rho)\) for the number of orders
of adding its boxes and \(c_\Sigma(\rho)\) for their total content.
For these small shapes \(p(\rho)=1\) except for
\(p((2,1))=2\).
The coefficient of \((\alpha,\beta)\) is
\begin{equation}\label{threeprefix}
 (-1)^{|\beta|}\binom3{|\alpha|}p(\alpha)p(\beta)\,
 q^{3+|\alpha|+c_\Sigma(\alpha)+c_\Sigma(\beta)}.
\end{equation}
Indeed the three prefix sizes add to \(3\), and the two orders
within the diagrams can be interleaved freely. For the last step
\(x\to x+3\), set \(z=6+x+\epsilon_Z\). Multiply
\eqref{threeprefix} by \(\sigma_Z(-1)^j q^z\), with \(j\)
the number of intervening particles. Add terms with a common
endpoint before squaring. To obtain \(P_C\) throughout this
calculation use the final origin \(6\) for the heights. Start
with \(t^6+t^7\) on the empty pair. A step of size \(b\) from
height \(z\) changes \(P_C\) by \((1-t)t^z(1-t^b)\), by creating
one vacancy and filling another. For instance the column of six
boxes on \(Y\) gives \(B_C=1\) and \(P_C=1-t+2t^7\).

For \(k=1\) the even-index entries \(a_{2j}\) in
Theorem~\ref{gianttest} are \([1]_j\) and the odd-index entries
vanish. From \eqref{bracketnum} and \eqref{threeprefix} we get
\[
\begin{array}{c|rrrrrrrr}
 j&\multicolumn{8}{c}{[1]_j\text{ in increasing order}}\\ \hline
 0\text{--}7   &1&0&0&0&0&14&0&4\\
 8\text{--}15  &22&25&44&56&89&167&216&288\\
 16\text{--}23 &360&409&487&520&532&551&554&572\\
 24\text{--}30 &576&562&576&576&576&576&575&
\end{array}
\]
These are nonnegative and there is no inversion at distance
greater than six.

For the other single-runner terms write \(M_z(t)=\sum_C h_C(z)B_C(t)\).
The same ten initial pairs give
\begin{equation}\label{lowz}
 \begin{aligned}
 M_0&=1,\qquad M_1=14t^4,\qquad
 M_2=18t^6+9t^7+14t^8,\\
 M_3&=2t^4+16t^6-2t^7+18t^8+16t^9+2t^{12},\\
 M_4&=2t^4-2t^5+O(t^6).
 \end{aligned}
\end{equation}
Here \(O(t^6)\) denotes a series divisible by \(t^6\).
All \(B_C\) except the column on \(Y\) are divisible by \(t^4\).
In fact this column has a unique path and accounts for the constant
one. Any smaller initial degree among the remaining squares would
give a positive coefficient in that degree, contrary to
Lemma~\ref{initialinterval} through degree \(6\) in \(q\).
The column has no vacancy of height \(1,\ldots,6\).

For \(k=2\) and degree \(13\) in \(t\), the column term is
\([2]_{13}=-2-2=-4\), the two negative coefficients coming from
\(M_3,M_4\). All contributing heights are below \(d\).
The two-runner term vanishes since its first possible degree is
\(d+7\), by the bound on two distinct vacancies in
Section~\ref{giantblock}. The remaining shape begins at \(2d>13\).
For \(k\ge4\) we have \(3k+7<(k-1)d\), so only the column enters.
In
\[
              [k]_{3k+7}=\sum_{z\ge0}(M_z)_{7+(3-z)k}
\]
the indices for \(z<3\) exceed the degrees in \eqref{lowz}.
For \(z\ge4\) the index is at most three and is negative as
soon as \(z\ge5\). Thus \((M_3)_7=-2\) is the entire coefficient.

It remains to prove positivity for \(k=3\). Put
\(A=[3],\ S=[2,1],\ T=[1,1,1]\).
Formula~\eqref{runnerblock} gives
\begin{equation}\label{threeblocks}
 \begin{aligned}
 F_d={}&(1-Y^3)(1-9Y^2+16Y^3-9Y^4+Y^6)A\\
       &+9Y^2(1-Y)^3(1-Y^2)S+6Y^3(1-Y)^3T .
 \end{aligned}
\end{equation}
Indeed the one-runner shapes give factors \(1,4Y^3,Y^6\)
times the third power sum of the runner weights. The two-runner
shapes give \(9(Y^2+Y^4)\) times the sum for two distinct
runners of sizes \(2,1\), and three singletons give \(6Y^3\)
times the ordered sum for three distinct runners. Subtracting
coincident runners gives \eqref{threeblocks}.

We record the small coefficient identities used to bound
\eqref{threeblocks} uniformly in \(d\). The three numerators
in \eqref{bracketnum} are symmetric about \(57/2\).
Indeed reflection gives \(B_{C^*}(t)=t^{18}B_C(t^{-1})\) and
\(P_{C^*}(t)=t^{13}P_C(t^{-1})\), by the complementary vacancies
proved in Section~\ref{giantblock}. Their first halves are as
follows, using the last move in \eqref{threeprefix}.
\begin{center}
\begingroup
\setlength{\tabcolsep}{4.5pt}
\small
\begin{tabular}{r|rrr@{\hspace{1.7em}}r|rrr}
\toprule
 \(j\)&\(R_3\)&\(R_{2,1}\)&\(R_{1,1,1}\)&
 \(j\)&\(R_3\)&\(R_{2,1}\)&\(R_{1,1,1}\)\\
\midrule
  0& 1& 1& 1& 15& -2& 23& -71\\
  1& 0& -1& -3& 16& -11& -39& -77\\
  2& 0& -1& 3& 17& 2& 50& 278\\
  3& -1& 1& -1& 18& 14& 44& -232\\
  4& 0& 0& 0& 19& 2& -34& 134\\
  5& 0& 0& 0& 20& 23& 7& 47\\
  6& 0& 0& 0& 21& 8& 81& 131\\
  7& 14& 16& 20& 22& 52& 81& -233\\
  8& 0& -14& -54& 23& 23& -35& 221\\
  9& 0& -16& 48& 24& -18& 16& 222\\
 10& -14& 14& -14& 25& 65& 163& 479\\
 11& 0& 0& 0& 26& 20& 49& -451\\
 12& 18& 32& 60& 27& 82& 13& 223\\
 13& 11& -7& -127& 28& -15& 143& 411\\
 14& 14& -11& 137&&&&\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Each entry in a column headed \(R\) means \([t^j]R\).
The three reciprocal denominators have coefficients, for \(j\ge0\),
\[
          \mathbf1_{3\mid j},\qquad
          \lfloor j/2\rfloor+1,\qquad \binom{j+2}{2},
\]
respectively. Thus the table specifies every \(A_j,S_j,T_j\)
by three finite sums. For example
\(A_{12}=1-1+18=18\),
\(S_7=4-4-3+3+16=16\) and \(T_7=36-84+63-15+20=20\).

By symmetry it suffices to treat \(0\le j\le27+9d/2<9d\).
Set
\[
\begin{aligned}
 D&=9(S-A), & E&=15A-27S+6T, & G&=-9A+18S-18T,\\
 J&=9A+18S+18T, & U&=-15A-27S-6T, & V&=9(A+S).
\end{aligned}
\]
With \(u=j-3d,\ v=j-4d\), expansion of \eqref{threeblocks} gives
\begin{equation}\label{thirdexpand}
 [t^j]F_d=A_j+D_{u+d}+E_u+G_v+J_{v-d}+U_{v-2d}+V_{v-3d}.
\end{equation}
The upper bound on \(j\) gives \(d\ge2v-54\). Define
\(W_v=E_{v+\max(7,2v-54)}+G_v\) for \(v\ge13\).
The following table gives the minima needed for this one-variable
bound, with \(a{:}b\) denoting the integer interval \([a,b]\). Write \(\nabla E_i=E_{i+1}-E_i\) and
\(\Delta X_i=X_{i+6}-X_i\). The last three columns are minima
over \(57\le i\le62\). An empty entry is unused.
\begin{center}
\begingroup
\small
\setlength{\tabcolsep}{3.9pt}
\begin{tabular}{c|rrrrrr|rrr}
\toprule
 \(X\)&\(0{:}6\)&\(7{:}11\)&\(12{:}13\)&\(14{:}16\)&\(17{:}19\)&\(20{:}56\)&
 \(X\)&\(\Delta X\)&\(\Delta^2 X\)\\
\midrule
 \(A\)&0&0&11&0&2&20&186&0&0\\
 \(D\)&0&18&144&306&864&1476&153684&31104&0\\
 \(E\)&-6&-102&-252&-384&-672&2070&5927796&2643840&497664\\
 \(\nabla E\)&&&&&240&1032&405810&82944&0\\
 \(J\)&0&144&1647&3186&8496&24903&19486764&8273664&1492992\\
 \(W\)&&&&1644&8970&33759&35896392&16205184&2985984\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
For the two adjacent endpoints we have \(D_{19}=1512\) and
\(W_{13}=2070-675=1395\).
For clarity, the table follows by convolution with the three
displayed reciprocal coefficients. Equivalently, a factor
\(1/(1-t^a)\) replaces an entry by itself plus the new entry
\(a\) places earlier, starting at zero. The first numerator row
gives \(A_0=S_0=T_0=1\), so \(D_0=0,\ E_0=-6,\ J_0=45\).
At index seven we get \(D_7=18,\ E_7=-102,\ J_7=774\).
From index \(57\) onwards each column of the convolution has
degree at most two on each residue modulo six. This applies to
\(W_i=E_{3i-54}+G_i\) there as well. Hence \(\Delta^2\) is
constant on each such residue. Explicitly, for \(57\le i\le62\)
and \(h\ge0\),
\[
 X_{i+6h}=X_i+h\Delta X_i+\binom h2\Delta^2 X_i .
\]
The last three columns therefore extend the lower bounds indefinitely. In particular \(A,D,J\ge0\),
\(V=18A+D\ge0\), \(E\) is nondecreasing from \(17\), and
\(W_v>0\) for \(v\ge13\).

First consider \(D_{u+d}+E_u+G_v\).
If \(u<0\) the last two terms are zero. For \(0\le u\le6\)
the sum is at least \(18-6\). For \(7\le u\le11\), one has
\(v\le4\) and \(u+d\ge14\), giving at least \(306-102-9\).
For \(u\ge12\) and \(v\le12\), one has \(u+d\ge19\), giving at
least \(1476-672-738\). Here we used
\[
 (G_0,\ldots,G_{12})=(-9,0,0,0,0,0,0,-198,-72,-72,-72,-72,-738).
\]
Finally if \(v\ge13\), then \(u=v+d\ge20\), so monotonicity yields
\(E_u+G_v\ge W_v>0\).

It remains to check \(J_{v-d}+U_{v-2d}\). If \(r=v-2d\ge0\), then
\(r\le27-3d/2\le16\) since \(r\) is integral and \(d\ge7\).
The coefficients of \(U\) through index \(16\) are
\[
 \begin{gathered}
 (-48,0,0,0,0,0,0,-762,-90,-90,-90,-90,\\
 \hfill -1584,-1248,-2238,-3072,-2250).
 \end{gathered}
\]
For \(r\le6\) the sum is at least \(144-48\), and for
\(7\le r\le16\) it is at least \(3186-3072\), since \(v-d=r+d\).
For \(r<0\) only the nonnegative term remains.
This proves \eqref{thirdexpand} is nonnegative for every \(d>6\).
\end{proof}

\begin{example}
At \(d=7,\ k=3,\ j=28\) one has \(u=7,\ v=0\). The four contributing
terms of \eqref{thirdexpand} give
\[
              [t^{28}]F_7=104+306-102-9=299 .
\]
For the same length, the second copy had produced \(-4\) at
\(t^{13}\), and a fourth copy gives \(-2\) at \(t^{19}\).
Thus two consecutive changes of sign behavior occur even at the
first allowed length.
\end{example}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(C)}]
For \(k=1\) apply Theorem~\ref{gianttest}. Its bound is linear
in \(m+1\) for fixed \(\ell(\mu)\) by \eqref{parameters}.
For \(k\ge2\) apply Theorem~\ref{repeatedtest} to each residue
with the common bound \eqref{linearcut}.
\end{proof}

\section{Families with independent integer parameters}\label{families}

\subsection{Sets of possible first parts}\label{listfirst}

For a fixed nonempty tail \(\mu\) of size \(m\), Section~\ref{blocksection}
treats \(d>m\).
We now include the entire range \(d\ge\mu_1\). Within each progression
of the form \eqref{gapdef}, all integer parameters
can vary independently and every choice gives a positive partition.
We need no hypothesis on the signs of the tail amplitudes.

\begin{theorem}\label{tailfamilies}
Fix a nonempty tail \(\mu\) of size \(m\), a multiplicity \(k\ge1\)
and \(r=k+\ell(\mu)\), even in type \(D\). With \(n_1=1\) and \(n_0=4\), define
\[
 d_0=\max\{\mu_1,\lceil(n_\delta-m)/k\rceil\},\qquad
 B_*=\begin{cases}
 \max\{d_0,L_\delta(\mu)+2m+\delta\}& k=1,\\
 D_* \text{ of \eqref{linearcut}}& k\ge2.
 \end{cases}
\]
The set of \(d\ge d_0\) for which \((d^k,\mu)\) is positive consists of
\begin{enumerate}[label=\textup{(\roman*)}]
\item a union of proper generalized arithmetic progressions in
\([d_0,B_*)\) of rank bounded solely in terms of \(r\), and
\item the infinite progressions \(d'+k\NN\) for exactly those
\(B_*\le d'<B_*+k\) for which \(((d')^k,\mu)\) is positive.
\end{enumerate}

Here \(B_*=O_r(m+1)\), and the bounded part requires at most
\(O_r((m+1)^{2/3}\log^{O_r(1)}(m+2))\) progressions.
\end{theorem}

We first prove a statement in which several parts may vary at once.

\begin{theorem}\label{affinefamilies}
Let \(M\ge2\) and \(r\ge1\) be integers. Let the \(r\) parts
\(\lambda_i(d)=a_i d+b_i\) be integral affine functions on an
interval of integers in \([-M,M]\). Retain only ordered positive parts at
most \(M\), with the stated type and size restrictions. The values
of \(d\) giving positive partitions can be written as a union of
\(O_r(M^{2/3}\log^{O_r(1)}M)\) proper generalized arithmetic
progressions of rank \(O_r(1)\).
\end{theorem}

\subsection{Polynomial strips and their boundaries}\label{bands}
Retain the integer interval cut out by the order, size and rank
conditions, discarding the whole interval if the parity of the
number of parts is inadmissible. The cases of zero or one parameter
value are immediate. Fix a permutation and its cycle colors in
Section~\ref{partstests}. Cycle balance imposes affine equations.
On a balanced cycle all sites differ from its initial site by
integral affine functions of the parts. Each ascent gives an upper
bound and each descent a lower bound for that initial site.
Every nontrivial cycle has both, and a fixed point is impossible.
Split at all changes of the extreme bounds, empty intervals and
balance equalities, retaining singleton ties separately. The number
of pieces is bounded in terms of \(r\).

On each piece the sum in \eqref{signedexcess} for this permutation
and coloring, when nonempty, is its sign times a power of \(q\)
with affine exponent times
\(\prod_C(1-q^{|C|n_C})/(1-q^{|C|})\), where \(n_C\) is the number
of initial sites in the interval for \(C\). Each factor is a finite
geometric sum. There are at most \(r\) cycles. With
\(K=\lcm(1,\ldots,2r)\), use the common denominator \((1-q^K)^r\)
to obtain
\begin{equation}\label{sparse}
 \kappa_\delta N^\delta_\lambda(q)=
 \frac{\sum_\nu c_\nu q^{E_\nu}}{(1-q^K)^r}.
\end{equation}
The \(c_\nu\) are integers and the \(E_\nu\) integral affine forms in the parts.
All list lengths and all coefficients of these forms in the original
parts are bounded in terms of \(r\). The identity holds formally by
rationality.
Write \(d=\rho+Kx\), \(0\le\rho<K\), \(x\) integral.
For each \(0\le b<K\) use the terms with \(E_\nu\equiv b\bmod K\),
writing \(E_\nu=b+Ks_\nu(x)\). The quotient \(s_\nu(x)\) is an
integral affine function, called the start of the term.
Subdivide at changes of order, including singleton ties. At a
shared start all terms become active together.
For each pair of successive distinct starts \(a(x)<c(x)\), put
\begin{equation}\label{strip}
 P(x,y)=\sum_{s_\nu\le a}c_\nu
              \prod_{l=1}^{r-1}(y-s_\nu(x)+l).
\end{equation}
Here and below the sum is in the chosen residue. For \(a\le j<c\)
the value \(P(x,j)\) is \((r-1)!\) times the coefficient of \(q^{b+Kj}\) in
\eqref{sparse}, by multiplying \(r\) geometric series (the number
of weak compositions of \(j-s_\nu\) is
\(\binom{j-s_\nu+r-1}{r-1}\) by placing separators).
The terms before the first start vanish. Beyond and including the
last start the same formula with all terms active is a polynomial
in \(j\) vanishing for all sufficiently large \(j\), hence is zero
for each fixed admissible \(x\). Equivalently, for this \(x\) the
Laurent polynomial \(\sum_\nu c_\nu T^{s_\nu(x)}\) in each residue
is divisible by \((1-T)^r\), since the left side of \eqref{sparse}
is a polynomial in \(q\). Applying \((T\,d/dT)^h\) at \(T=1\) gives
\(\sum_\nu c_\nu s_\nu(x)^h=0\) for \(0\le h<r\), which also
proves the cancellation at ties. Empty lists impose no condition.

For each strip a coefficient is negative precisely when its integer
point lies in the open band condition
\begin{equation}\label{badband}
     a(x)-\tfrac12<y<c(x)-\tfrac12,\qquad P(x,y)<0 .
\end{equation}
The vertical bounds agree with \(a\le j<c\) at integral \(y=j\).
On the closed span of the integer parameter interval the bounds
are \(O_r(M)\) in absolute value by affinity and the part bounds.

\begin{lemma}\label{arcs}
After removing \(O_r(1)\) exceptional columns, the intervals can be
subdivided into \(O_r(1)\) intervals on each of which
\eqref{badband} is a union of \(O_r(1)\) open bands \(u(x)<y<w(x)\).
Each boundary is monotone and either convex or concave.
\end{lemma}
\begin{proof}
Discard identically zero tests, which have no negative region.
For the remaining polynomials and the two boundary lines take
distinct irreducible factors over \(\RR\). Cut the first axis at the
zeros of the factors in \(x\) alone, of the leading coefficients
in \(y\), and of the discriminants and pairwise resultants in
\(y\) of the other factors. These last polynomials are nonzero
by square-freeness and coprimality over \(\RR(x)\). On each open
interval the real roots are simple ordered graphs by the implicit
function theorem. They cannot meet or escape to infinity locally.
The signs between graphs are constant. Roots of \(P\) themselves
are excluded even at a root of even multiplicity.

On a graph \(F(x,y)=0\) the first and second derivatives have
numerators up to sign
\[
 F_x,\qquad F_{xx}F_y^2-2F_{xy}F_xF_y+F_{yy}F_x^2
\]
and denominators \(F_y,F_y^3\). For each numerator either \(F\)
divides it and the derivative vanishes identically, or its
resultant with \(F\) gives only finitely many further cuts. All
degrees and numbers of cuts are bounded in terms of \(r\) by
the determinant formula for resultants. Retain integer cut points
as singleton columns. The remaining arcs have the asserted
properties.
\end{proof}

For one band the column at \(x\) contains no integer exactly when
\begin{equation}\label{floorequality}
      \lfloor u(x)\rfloor=-\lfloor-w(x)\rfloor-1 .
\end{equation}
Indeed the smallest integer strictly above \(u\) is \(\lfloor u\rfloor+1\);
it must be at least \(w\), and \(u<w\).

\subsection{Polygonal boundaries on the integer columns}\label{boundarychains}

\begin{lemma}\label{chains}
Let \(I\) have integral endpoints, length \(D=O_r(M)\) and
\(|x|\le M^{O_r(1)}\) throughout. Suppose \(f\) is convex or concave
on \(I\) and bounded by \(O_r(M)\) in absolute value. Its floor
agrees on the integer columns with that
of a continuous polygonal function having \(O_r(M^{2/3})\) edges.
The affine formulas have rational coefficients with numerators
and denominators bounded by \(M^{O_r(1)}\).
\end{lemma}
\begin{proof}
For one column use a constant. For concave \(f\) take the upper
boundary of the convex hull of \((i,\lfloor f(i)\rfloor)\).
At integer \(i\) it lies between \(\lfloor f(i)\rfloor\) and
\(f(i)\) by concavity. For convex \(f\) take the lower boundary
through the hull of \((i,\lfloor f(i)\rfloor+1)\). Each chord
lies strictly above \(f\). At the integer columns its height is
at most \(\lfloor f(i)\rfloor+1\). Translate this boundary down
by \(1/(2D+2)\). Before translation any nonintegral height at an
integer column differs from its floor by at least \(1/D\), since
each edge joins lattice points. Hence every translated floor is
the desired one, also when the original height was integral.

The slopes on each chain are monotone, so each chain has at
most two pieces monotone in height. Their total length is
\(O_r(M)\). After merging collinear edges the directed edge
vectors are distinct. There are \(O(M^{2/3})\) integer vectors
of length at most \(M^{1/3}\), and at most \(O_r(M^{2/3})\)
longer edges by the length bound. This is the elementary
direction count behind the lattice curve estimate of
Jarn\'ik \cite{Jarnik}. The coordinate and translation bounds
give the claimed rational sizes.
\end{proof}

\begin{example}\label{roundband}
Consider a single band \((f(x),f(x)+1/3)\) with
\(f(x)=(x-5)^2/10+1/3\) on \([0,10]\).
The lower hull for \(f\) has successive vertices
\[
 (0,3),\ (1,2),\ (3,1),\ (7,1),\ (9,2),\ (10,3).
\]
At \(x=3\) its height is \(1\), while \(\lfloor f(3)\rfloor=0\).
The downward shift \(1/22\) in Lemma~\ref{chains} corrects the
floor there and preserves it at \(x=2\), where the hull has
height \(3/2\). The columns in which the band contains no integer
are precisely \(2+2z\) for \(0\le z\le3\) and the singleton \(5\).
Figure~\ref{fig:roundband} illustrates why width alone cannot
decide the test.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=1.02cm,font=\small]
 \foreach \x in {0,...,10}{
    \draw[black!12] (\x,0)--(\x,3.43);
    \node[below] at (\x,0) {\(\x\)};
 }
 \foreach \y in {1,2,3}{
    \draw[black!12] (0,\y)--(10,\y);
    \node[left] at (0,\y) {\(\y\)};
 }
 \draw[->,black!60] (-.12,0)--(10.52,0) node[right] {\(x\)};
 \draw[->,black!60] (0,-.10)--(0,3.65) node[above] {\(y\)};
 \path[fill=accent!16]
    plot[domain=0:10,samples=101] (\x,{(\x-5)^2/10+1/3})
    -- plot[domain=10:0,samples=101] (\x,{(\x-5)^2/10+2/3})--cycle;
 \draw[accent,thick] plot[domain=0:10,samples=101] (\x,{(\x-5)^2/10+1/3});
 \draw[accent,dashed] plot[domain=0:10,samples=101] (\x,{(\x-5)^2/10+2/3});
 \draw[ink,very thick] (0,3)--(1,2)--(3,1)--(7,1)--(9,2)--(10,3);
 \foreach \x/\y in {2/2,4/1,5/1,6/1,8/2}
    \draw[ink,fill=white,thick] (\x,\y) circle (2.3pt);
 \foreach \x/\y in {0/3,1/2,3/1,7/1,9/2,10/3}
    \fill[clay] (\x,\y) circle (2.6pt);
 \fill[white] (2.75,1.84) rectangle (7.25,3.44);
 \draw[ink,very thick] (3.20,3.10)--(3.88,3.10);
 \node[right,ink] at (3.97,3.10) {lower hull};
 \fill[clay] (3.54,2.62) circle (2.6pt);
 \node[right,clay] at (3.97,2.62) {inside the band};
 \draw[ink,fill=white,thick] (3.54,2.14) circle (2.3pt);
 \node[right,ink] at (3.97,2.14) {above the band};
\end{tikzpicture}
\caption{The shaded band has constant width \(1/3\). The marked points
are \((n,\lceil f(n)\rceil)\), and the dark line is their lower hull. Only the filled points lie in the band.}
\label{fig:roundband}
\end{figure}

\subsection{Linear inequalities and independent parameters}\label{liftfamilies}
Apply Lemma~\ref{chains} to \(u\) and \(-w\). If the second
polygonal function on a segment is \(L(x)=(p x+t)/q_0\) with
integral data and \(q_0>0\), use \(-L(x)-1/q_0\) for the
right side of \eqref{floorequality}. Its floor is
\(-\lfloor L(x)\rfloor-1\) at integer \(x\).

For each parameter residue, first take a common refinement of the
strip subdivisions and exceptional columns for all exponent residues
\(b\). There are \(O_r(1)\) pieces. On each common span merge the
sorted lists of breakpoints of all the chains. They give in total
\(O_r(M^{2/3})\) intervals of consecutive integer columns, since
one takes the union of the breakpoints. Shared ends may be assigned
to either side. On such an interval \(I\), write the replacements
for the two ends of band \(i\) as
\((p_{ij}x+t_{ij})/q_{ij}\), \(j=1,2\), with \(q_{ij}>0\) and
integral data. Introduce one coordinate \(k_i\) per band and impose
\begin{equation}\label{lift}
 x\in I,\qquad
 q_{ij} k_i\le p_{ij}x+t_{ij}\le q_{ij}k_i+q_{ij}-1
 \qquad(j=1,2).
\end{equation}
Take the closed real span of \(I\) for the linear bounds.
The resulting polytope has bounded dimension and boundedly many
inequalities. Its integer points project \emph{injectively} to \(x\),
because the two floors in \eqref{floorequality} determine \(k_i\) uniquely.
The projected integer points are exactly the positive columns. This remains
true if some replacement lines cross, since only their floors enter.
If there are no bands the system is just \(x\in I\).

The next lemma adapts the geometric subdivision of the slacks in
\cite[Lemma~8 of the preprint]{GR}. We give the argument to
ensure independent integral coordinates after projection.
\begin{lemma}\label{boxes}
Let \(P=\{z\in\RR^p:Az\le c\}\) be a bounded polytope defined
by \(h\) integral inequalities, with \(p,h=O_r(1)\) and all
entries and all coordinates on \(P\) bounded in absolute value
by \(M^{O_r(1)}\). Its integer points are a union of
\(\log^{O_r(1)} M\) images of integer boxes under changes of
lattice basis and integral translations, all contained in \(P\).
\end{lemma}
\begin{proof}
For nonempty \(P\), boundedness implies that \(A\) has full
column rank.

Write \(s_i(z)=c_i-A_i z\) for the slacks. For integer points sort
each slack into \(s_i=0\), setting \(D_i=1/2\), or
\(D_i\le s_i<2D_i\), with \(D_i\) a power of two with
nonnegative integral exponent. All slacks are at most \(M^{O_r(1)}\). There are
\(O_r((1+\log M)^h)\) choices. For each use the norm
\[
 \|v\|_D^2=\sum_i (A_i v/D_i)^2 .
\]
If \(z\) belongs to the chosen class and \(v\) is integral with
\(\|v\|_D\le1\), then \(z+v\in P\). Indeed \(|A_i v|\le D_i\), so a positive slack stays nonnegative.
For a zero slack the integral change has absolute value at most
\(1/2\), hence is zero.

In each nonempty class fix an integer point \(w_0\).
Every other point in the class has \(\|z-w_0\|_D\le\sqrt h\),
by the slack intervals. Choose a basis of \(\ZZ^p\) as in
\eqref{defect} for this norm. With \(\beta_j=\|b_j\|_D\)
and \(z-w_0=\sum_j n_jb_j\), Cramer's rule and Hadamard's
inequality give
\[
 |n_j|\le\frac{\sqrt h\prod_{i\ne j}\beta_i}
                   {\operatorname{covol}(\ZZ^p)}
 \le C_p\sqrt h/\beta_j,\qquad C_p=2^{p(p-1)/4}.
\]

Split each of these integer intervals into consecutive blocks of
cardinality \(1+\lfloor 1/(p\beta_j)\rfloor\), allowing a shorter
last block. There are at most \(4pC_p\sqrt h+2\) blocks per coordinate, by
dividing the number of integers in the interval by the block size
and rounding up. Any two integer
points of a product box have distance at most
\(\sum_j\beta_j\lfloor1/(p\beta_j)\rfloor\le1\).

Keep boxes meeting the class. The distance bound and the
slack inequalities then place every integer point of each
retained box in \(P\). This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{affinefamilies}]
The coefficients in \eqref{lift} satisfy the bounds of
Lemma~\ref{boxes} by Lemma~\ref{chains}. The coordinates are
bounded as well, since \(x=O_r(M)\) and all the prescribed
floors are \(O_r(M)\). Each box projects injectively onto the
first coordinate by \eqref{lift}, giving a proper progression.
The map \(x\mapsto \rho+Kx\) preserves properness.
The exceptional positive columns contribute only \(O_r(1)\)
singletons. Summing over all segments and residues gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tailfamilies}]
Below \(B_*\) use Theorem~\ref{affinefamilies} with
\(M=\max(2,m,B_*)\). At and above \(B_*\) apply
Theorem~\ref{gianttest} or Theorem~\ref{repeatedtest}.
The exceptional type \(D\) length for the tail \((1)\)
has already been excluded by \(d_0\).
\end{proof}

\subsection{Simultaneous lists and examples}\label{wholefamilies}

\begin{corollary}\label{allfamilies}
For integers \(r\ge1\) and \(X\ge2\), all positive partitions with
\(r\) parts at most \(X\) are a union of
\[
 O_r\!\left(X^{r-1/3}\log^{O_r(1)}(2X)\right)
\]
families of the form
\[
 \lambda=\alpha+(1,\ldots,1)\sum_j b_j z_j,\qquad 0\le z_j\le u_j,
\]
with independent integer parameters, proper within each family.
At prescribed total size \(n\ge 4\) and \(r\ge2\) one can instead
list all positive partitions with \(r\) parts using the direction \((1,0,\ldots,0,-1)\)
in \(O_r(n^{r-4/3}\log^{O_r(1)}(2n))\) families.
\end{corollary}
\begin{proof}
For the first claim choose the \(r-1\) successive differences from
\([0,X-1]\), then let the last part vary, recovering all parts by
addition. For the second choose the \(r-2\) middle parts in
\([1,n]\), let the first vary and recover the last by subtraction.
The order and size inequalities cut out an integer interval, possibly
empty. Apply Theorem~\ref{affinefamilies} to each interval with
\(M=X\) or \(M=n\), respectively. There are at most \(X^{r-1}\)
intervals in the first case and at most \(n^{r-2}\) in the second,
which gives the claims.
\end{proof}

This gives another way to generate the entire classification without
choosing a tail. For each \(r\) and \(j\ge1\) use the first construction
with \(X=2^j\). Starting at \(j=2\) impose the additional linear bound
\(\lambda_1>X/2\) before constructing the families. These ranges
exhaust all shapes, and different ranges do not overlap. The
fixed-size construction works as well when two or more of the
parts coincide, since equality columns were retained throughout.

\begin{example}\label{tailexample}
For the tail \((2,2,1)\) the resulting sets of first parts can be
written as
\[
 \begin{array}{c|c}
 B,C & \{2+2z:z\in\ZZ,\ 0\le z\le1\}\ \cup\ (6+\NN)\\
 D   & \{2\}\ \cup\ (6+\NN).
 \end{array}
\]
For \(d>5\) the inequalities \(2>1\) and \(d>2+2+1\) give
positivity directly by Proposition~\ref{strictblocks}.

For \(2\le d\le5\) put \(P=N^\delta_{(d,2,2,1)}\).
The table gives \((P(1),\sum_j |[q^j]P|)\). Equality of the two
entries is equivalent to positivity.
\begin{center}
\begin{tabular}{crrrr}
\toprule
\(d\)&2&3&4&5\\
\midrule
\(B,C\)&\((768,768)\)&\((384,512)\)&\((512,512)\)&\((640,704)\)\\
\(D\)&\((384,384)\)&\((192,256)\)&\((256,288)\)&\((320,352)\)\\
\bottomrule
\end{tabular}
\end{center}
Here is the expansion giving the entries. Write \(a_{C,i}\)
for the coefficient of \(q^i\) at configuration \(C\) after
each prefix, starting with the vacuum of weight one. For
\((m,b)=(0,1),(1,2),(3,2),(5,d)\), the new coefficients are
\[
 a'_{C',j}=
 \sum_{C,Z,x:\ C\xrightarrow{Z,x,b}C'}
   (-1)^{h(C,Z,x,b)}\sigma_Z a_{C,\,j-m-x-b-\epsilon_Z}.
\]
Here the arrow is the move \(x\to x+b\) on board \(Z\),
and \(h\) counts the intervening beads. Total size is at most
ten, so no site below \(-10\) can participate.
After the first three steps
there are \(28\) nonzero entries, \(16\) of absolute value one
and \(12\) of absolute value two. After the fourth step use
\(\kappa_\delta[q^j]P=\sum_{C,i}a_{C,i}a_{C,j-i}\) by
\eqref{sumofsquares}. In particular for \(d=4\) in type \(D\)
the negative terms are \(-2q^{11}-12q^{23}-2q^{35}\).
\end{example}

\begin{example}\label{earlyrepeat}
In type \(D\), take \(\mu=(3,1^5)\) and \(k=2\). The full set of
positive lengths is
\[
             \{5\}\ \cup\ \{8+z:z\in\ZZ,\ 0\le z\le2\}.
\]
In particular both residues fail eventually, yet both occur at
positive lengths greater than \(m=8\).

To check the finite part, put \(P_d=N^0_{(d^2,\mu)}\) and let
\(b(P)=\sum_i\max\{0,-[q^i]P\}\). Use the expansion in
Example~\ref{tailexample} with lengths \(1,1,1,1,1,3,d,d\) in this order
and the corresponding prefix sums. All moves have source at
least \(-28\), since the total size is at most \(28\). This gives
\[
\begin{array}{c|rrrrrrrr}
 d&3&4&5&6&7&8&9&10\\ \hline
 b(P_d)&798&410352&0&442604&924&0&0&0 .
\end{array}
\]

For the unbounded range, use the vacancy series \(G_C\) from the
proof of Theorem~\ref{repeatedtest} and set
\[
 \mathcal A(q)=\tfrac12\sum_C f_C(q)^2G_C(q^4),\qquad
 \mathcal S(q)=\tfrac12\sum_C f_C(q)^2G_C(q^2)^2 .
\]
For \(d>8\), formula \eqref{runnerblock} gives, with \(Y=q^{2d}\),
\[
 P_d=(1-Y)^2\big((1-Y^2)\mathcal A(q)+2Y\mathcal S(q)\big).
\]
Indeed the column and row on one runner give
\((1+Y^2)(1-Y^2)\mathcal A\), and the ordered pair of singletons
gives \(2Y((1-Y)^2\mathcal S-(1-Y^2)\mathcal A)\) after removing
equal sites.

Write \(S_j=[q^{2j}]\mathcal S\), so \(A_j=[q^{2j}]\mathcal A\)
and \(D_j=2(S_j-A_j)\). The first six steps of the same recursion
leave \(171\) states with nonzero amplitudes. For each such state
form \(G_C(X)\) through degree \(14\) by counting the vacancies at
sites \(-8,\ldots,6\) on both boards. Substitution gives
\[
 A_{25}=-322,\qquad S_1=S_3=0,\qquad
 (D_0,\ldots,D_{14})=(0,0,0,0,0,0,0,0,4,8,8,8,8,112,8).
\]
With negative subscripts interpreted as zero, for every \(d\ge11\)
we therefore have
\[
 [q^{50}]P_d=A_{25}+D_{25-d}-4S_{25-2d}\le-322+112<0 .
\]
Here \(25-2d\) is negative or belongs to \(\{1,3\}\), and
\(3d>25\). This proves the claimed list.
\end{example}

\keepblock{9\baselineskip}
\small
\pdfbookmark[1]{References}{references}

\end{document}